\documentclass[11pt,reqno,letterpaper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable}
\usepackage{array}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,
  pdftitle={Weyman's equations of nilpotent orbit closures and Finkelberg-Mirkovic schemes in type A in every characteristic}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\FM}{\mathrm{FM}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Ob}{\overline{\mathcal{O}}}
\newcommand{\orb}{\mathcal{O}}
\newcommand{\pr}[2]{\langle #1,#2\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\lean}[1]{\texttt{#1}}

\newcommand{\FMK}{Finkelberg--Mirkovi\'c}
\newcommand{\Pl}{Pl\"ucker}
\begin{document}

\title[Weyman's equations in every characteristic]{Weyman's equations of nilpotent orbit closures and Finkelberg--Mirkovi\'c schemes in type $A$ in every characteristic}

\author[]{Brandon Barker}
\urladdr{https://brandonbarker.me/proofs/}


\begin{abstract}
Let $K$ be an algebraically closed field of any characteristic. For every partition $\mu$ of an integer $N\ge 1$, we prove that the ideal generated by Weyman's generators equals the ideal of all polynomials vanishing on the orbit of nilpotent $N\times N$ matrices of Jordan type $\mu$. Weyman proved this in characteristic zero, and Muthiah, Weekes and Yacobi asked whether it holds in positive characteristic. For $d\ge 2$, $G=\mathrm{GL}_d$ or $\mathrm{SL}_d$ and every dominant coweight $\lambda$ of $G$, we prove that the Finkelberg--Mirkovi\'c scheme $\mathrm{FM}_\lambda$, defined by the two-sided pole bounds for all Weyl modules, equals the reduced Schubert variety $\mathrm{Gr}_{\le\lambda}$ in the affine Grassmannian of $G$. Over the complex numbers this was known for $\mathrm{SL}_d$. We work with the ideal $J_\mu$ generated by coefficients of minors of $z-X$, which Weyman's generators also generate over every field. Linear relations among Pl\"ucker functions over the orbit are identified by computing the dimensions of the weight spaces of an exterior power modulo the Tanisaki relations. In positive characteristic a Frobenius splitting on Bott--Samelson varieties shows that every equation of the orbit closure comes from these relations and the equations of the nilpotent cone. Radicality of $J_\mu$ passes to characteristic zero by spreading out, and the statement on $\mathrm{FM}_\lambda$ follows by comparing Fitting ideals. All results have been formalized in Lean.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $K$ be an algebraically closed field. The nilpotent $N\times N$ matrices over $K$ fall into finitely many conjugacy classes $\orb_\mu$, indexed by the partitions $\mu$ of $N$ that record the sizes of their Jordan blocks. The closure $\Ob_\mu$ of such a class is a classical object of algebraic geometry and representation theory. A basic question asks for explicit generators of its ideal, that is, of the ideal $I(\orb_\mu)$ of all polynomials in the matrix entries that vanish on $\orb_\mu$.

De Concini and Procesi~\cite[p.~205 and \S1.4]{DCP} proposed a family of generators built from complete symmetric functions and determined the intersection of $\Ob_\mu$ with the diagonal matrices. Tanisaki~\cite[pp.~575--576]{Ta} proposed a simpler family, consisting of coefficients of powers of $z$ in the minors of $z-X$ for the generic matrix $X$, and showed that it cuts out $\Ob_\mu$ set-theoretically. Eisenbud and Saltman~\cite[pp.~176 and~195--197]{ES} extended the question to their rank varieties. In 1989 Weyman~\cite[p.~229 and Theorem~4.6]{We89} proved these conjectures in characteristic zero by the geometric method for syzygies and gave a shorter list of generators. He returned to the subject in his book~\cite[\S8.2]{W03}, which we know only through its preface, summaries and reviews, and through~\cite[\S5.4]{KLMW}. Kreiman, Lakshmibai, Magyar and Weyman gave another proof in characteristic zero~\cite[\S5.4]{KLMW}. Minimal generating sets in characteristic zero were found by Weyman for the partitions $(e^c,f)$~\cite[Theorem~1]{W02} and by Huang in general~\cite[Theorem~3.3]{Hu}.

In arbitrary characteristic, generators were known for hooks $(r,1^{N-r})$, as recorded in~\cite[\S5.2]{KLMW}; in this case Shimozono and Weyman~\cite[\S8.2]{SW} rely on a theorem of Hesselink~\cite{He}, which we cite through them. For square-zero matrices, that is, for $\mu=(2^r,1^{N-2r})$, generators are due to Strickland~\cite[Theorem~1.2]{St}, whose paper we know from an excerpt of its first two pages and through~\cite[\S5.2]{KLMW} and~\cite[proof of Corollary~5.10]{PR}; see also~\cite[Theorem~2]{W02}. For $\mu=(e^c,f)$, Muthiah, Weekes and Yacobi~\cite[Theorem~3.8]{MWY2} proved that the scheme of $N\times N$ matrices $A$ with $A^e=0$ and $\det(z-A)=z^N$ is reduced, as conjectured by Pappas and Rapoport~\cite[Conjecture~5.8]{PR}. In 2017 the same authors had written that ``it is not known whether Weyman's generators are correct in positive characteristic''~\cite[\S1.3.2]{MWY1}.

\subsection{Main results}\label{sec:main}
Let $\mu=(\mu_1\ge\dots\ge\mu_N\ge 0)$ be a partition of $N\ge 1$, and let $X=(x_{ab})$ be the generic $N\times N$ matrix. For subsets $P,Q\subset\{1,\dots,N\}$ with $i$ elements each and for $i\le p$, put
\[
v^{(p)}_{P,Q}=\sum_{\abs J=p-i}X(P,J\mid Q,J),
\]
where the sum runs over subsets $J\subset\{1,\dots,N\}$. Here $X(P,J\mid Q,J)$ is the minor of $X$ whose rows are the elements of $P$ followed by those of $J$ and whose columns are the elements of $Q$ followed by those of $J$, each set in increasing order; it is zero if an index is repeated. Let $V_{i,p}$ be the span of the $v^{(p)}_{P,Q}$~\cite[p.~237]{We89},~\cite[\S5.4]{KLMW}. Thus $V_{0,p}$ is spanned by the sum of the principal $p\times p$ minors, and $V_{p,p}$ by all $p\times p$ minors. Put $p_i=\mu_1+\dots+\mu_i-i+1$. By \emph{Weyman's generators} for $\mu$ we mean the functions $v^{(p)}_{P,Q}$ spanning the spaces
\[
V_{0,p}\quad(1\le p\le N)\qquad\text{and}\qquad V_{i,p_i}\quad(i\ge 1,\ i\le\min(p_i,N-p_i)).
\]

\begin{theorem}\label{thm:weyman}
Let $K$ be an algebraically closed field of any characteristic and $\mu$ a partition of $N\ge 1$. Then the ideal generated by Weyman's generators for $\mu$ equals $I(\orb_\mu)$.
\end{theorem}

Weyman~\cite[Theorem~4.6]{We89} states his list with the irreducible summands $U_{i,p}$ of the span of the $p\times p$ minors, which are available in characteristic zero. We use the spaces $V_{i,p}$ with the same indices, as in~\cite[Theorem~5.4.3]{KLMW}; these are defined in every characteristic~\cite[\S1]{W02}. The range of $i$ is the one in which $V_{i,p_i}$ is defined in~\cite[\S5.4 and Proposition~5.4.5]{KLMW}; see also~\cite[Theorem~2.2]{Hu}. On p.~238 of~\cite{We89} the corresponding condition is printed with the index $p_i$, called $v(i)$ there, in place of $i$. Theorem~\ref{thm:weyman} answers the question of~\cite[\S1.3.2]{MWY1} affirmatively.

Our second result concerns the affine Grassmannian $\Gr_G$ of $G=\GL_d$ or $\SL_d$. Its points over a commutative $K$-algebra $R$ are lattices $L\subset R((t))^d$, with trivial determinant when $G=\SL_d$. For a dominant coweight $\lambda=(\lambda_1\ge\dots\ge\lambda_d)\in\Z^d$ of $G$, the spherical Schubert variety $\Gr_{\le\lambda}$ is the reduced closure of the orbit $G(K[[t]])\,t^\lambda$. For each dominant weight $\eta$ of $G$, a lattice $L=gR[[t]]^d$ determines a lattice $L_\eta=gL^0_\eta$ in $V(\eta)\otimes R((t))$, where $V(\eta)=\Ind_B^G(-w_0\eta)^*$ is the Weyl module, $L^0_\eta=V(\eta)\otimes R[[t]]$ and $w_0$ is the longest element of the Weyl group. The \emph{\FMK{} scheme} $\FM_\lambda\subset\Gr_G$ is cut out by the conditions
\[
t^{-\pr{\lambda}{w_0\eta}}L_\eta\subset L^0_\eta\subset t^{-\pr{\lambda}{\eta}}L_\eta
\]
for all dominant weights $\eta$. Precise definitions are given in Section~\ref{sec:fm}.

\begin{theorem}\label{thm:fm}
Let $K$ be an algebraically closed field of any characteristic, $d\ge 2$, $G=\GL_d$ or $\SL_d$, and $\lambda$ a dominant coweight of $G$. Then $\FM_\lambda=\Gr_{\le\lambda}$, in the sense that the two have the same points over every commutative $K$-algebra.
\end{theorem}

By Corollary~\ref{cor:minor}, on each frame $g$ the bounds for all Weyl modules are equivalent to bounds on the minors of $g$ alone, that is, to the conditions for the exterior powers of the standard representation.

\subsection{History of the second problem}
Finkelberg and Mirkovi\'c~\cite[\S10.3]{FM} stated, without proof, a description of orbit closures in the affine Grassmannian by bounds on lattices in representations. They worked over $\C$ with simply connected groups~\cite[\S1.2]{FM}, using symmetric bounds and a condition on dimensions. Kamnitzer, Webster, Weekes and Yacobi~\cite[Conjectures~2.14 and~2.20]{KWWY} conjectured generators for the ideals of transverse slices and observed that their conjecture would imply Weyman's theorem~\cite[Remark~2.17]{KWWY}. Kamnitzer, Muthiah and Weekes~\cite[Conjecture~1.1]{KMW} formulated the reducedness conjecture, and Zhu~\cite[Remark~2.1.7]{Zh} recorded it as an open question.

Over $\C$, Kamnitzer, Muthiah and Weekes~\cite[Theorem~1.4]{KMW} proved the conjecture for coweights $a\omega_i+b\omega_{i+1}$ of $\SL_n$, which include all coweights of $\SL_2$ and $\SL_3$. Together with Yacobi~\cite[Theorem~1.2 and \S1.2.2]{KMWY} they proved it for all coweights of $\SL_n$, using Weyman's theorem. Muthiah, Weekes and Yacobi~\cite[\S1.3.2]{MWY1} then named as a longer term goal ``to prove the type A conjecture in all characteristics and without bootstrapping from Weyman's work''. As a first success in this program~\cite[\S1.2]{MWY2}, they showed in arbitrary characteristic that certain schemes of lattices between $t^a\Lambda_0$ and $t^{-b}\Lambda_0$ are reduced, where $\Lambda_0$ is the standard lattice; these arise from multiples of $\omega_1$ and $\omega_{n-1}$ and their intersections~\cite[Propositions~3.1 and~3.3, Corollary~3.9]{MWY2}.

Kisin, Pappas and Zhou~\cite[\S4.2.5, Definition~4.2.6]{KPZ} gave the two-sided formulation with Weyl modules over general fields that we adopt, and showed that the two schemes have the same tangent spaces in certain cases~\cite[Remark~4.3.16]{KPZ}. The earlier formulation~\cite[\S\S2.1 and~2.3]{KMW} uses irreducible representations and a one-sided bound, in a convention that differs by a twist by $-w_0$~\cite[Remark~4.2]{BHY1}; duality relates the two sides~\cite[Remark~4.2]{BHY1},~\cite[Remark~4.2.8(3)]{KPZ}. The first two arXiv versions of~\cite{KPZ} exchange the two bundles in the bounds together with the direction of the isomorphism between them, and add a condition on determinants. That condition follows from the bounds for the determinant character of the Weyl module, as in~\cite[Lemma~3.3]{BHY2}. Over $\C$, Besson, Hong and Yu found nonreduced \FMK{} schemes in types $E_6$, $E_7$ and $E_8$~\cite{BHY1} and then in every type other than $A$ and $C$~\cite{BHY2}.

Haines~\cite[Proposition~6.4]{Ha} describes the points of orbit closures over a field of characteristic zero by similar bounds. According to~\cite[\S4.2.5 and Remark~4.2.8(1)]{KPZ}, forthcoming work of Haines and Jin~\cite{HJ} considers such a description over general fields and identifies $\Gr_{\le\lambda}$ with the reduced subscheme of $\FM_\lambda$ over a general perfect field; see also~\cite[\S4]{BHY1}.

Theorem~\ref{thm:fm} proves the conjecture for $\GL_d$ and $\SL_d$ in every characteristic, in the formulation of~\cite{KPZ}. The proof does not use Weyman's theorem. The case $d=1$, a torus, lies outside type $A$.

\subsection{What is new}
To our knowledge, neither theorem was previously known in positive characteristic for all partitions or all coweights. The newest status source known to us, from November 2026, cites for type $A$ only the theorem of~\cite{KMWY} over $\C$~\cite[\S1]{BHY2}. We also believe that the following intermediate steps are new: the comparison of Weyman's list with the coefficients of minors of $z-X$ over every field (Proposition~\ref{prop:gen}), the identification of the linear relations among \Pl{} functions over the orbit in every characteristic through the dimensions of the weight spaces of a module presented by the Tanisaki relations (Proposition~\ref{prop:lin} and Theorem~\ref{thm:dim}), and the lower bound for these dimensions by evaluation at a Jordan matrix (Lemma~\ref{lem:lower}). The dimensions themselves are known in other presentations; see Remark~\ref{rem:dim}.

The strategy is known. Magyar~\cite[\S2.1]{Mg} and Kreiman, Lakshmibai, Magyar and Weyman~\cite[\S5.2 and Proposition~5.2.4]{KLMW} proposed to derive the equations of $\Ob_\mu$ from the linear equations of an affine Schubert variety in its \Pl{} embedding. The passage between lattices and matrices is that of~\cite[\S4]{PR} and~\cite[\S2.3]{MWY2}. The upper bound for the dimensions adapts the filtration of Garsia and Procesi~\cite[\S6]{GP} in the form given by Griffin~\cite[\S4.1]{Gr}. The geometric facts behind our argument, namely Frobenius splitting, the Demazure character formula and generation of ideals of Schubert subvarieties in degree one, are classical; we give references and direct proofs in Sections~\ref{sec:bs} and~\ref{sec:deg}.

A recent preprint of Liu and Liu~\cite[Theorem~1.1]{LL} studies a different object, the shuffle ideal of the Grassmannian of subspaces invariant under one fixed nilpotent matrix. Work in the Tau Ceti library~\cite{TauCeti} defines the \FMK{} bounds, compares tangent spaces and defines a bounded subfunctor, without claiming reducedness (pull requests \href{https://github.com/TauCetiProject/TauCeti/pull/23715}{23715}, \href{https://github.com/TauCetiProject/TauCeti/pull/24618}{24618} and \href{https://github.com/TauCetiProject/TauCeti/pull/25124}{25124}).

\subsection{Limits}
We treat only type $A$: nilpotent matrices and the groups $\GL_d$ and $\SL_d$. In particular nothing is proved in type $C$. We do not determine minimal generating sets. We do not treat the generators conjectured by De Concini and Procesi~\cite{DCP}, the rank varieties of~\cite{ES} containing non-nilpotent matrices, the conjecture on the filtration of the coordinate ring in~\cite[\S5.2]{KLMW}, or the Poisson ideals of transverse slices~\cite{KWWY},~\cite[Conjecture~1.5]{KMW}, although over $\C$ the latter follow from reducedness of $\FM_\lambda$ by~\cite[Theorem~1.6]{KMW}.

We prove nothing inside the affine Grassmannian of $\mathrm{PGL}_d$. Besson, Hong and Yu define \FMK{} schemes for adjoint groups over $\C$ as schematic images of schemes for a central extension~\cite[\S3.1, Definition~3.7]{BHY2}, and note that~\cite{KMWY} does not address non-neutral components for $\mathrm{PGL}_n$~\cite[\S1]{BHY2}.

Nor do we treat local models in mixed characteristic. Pappas and Rapoport introduced the flat local model in the ramified case, related it to a scheme of matrices, and described it conditionally on the conjecture of De Concini and Procesi~\cite[\S4 and Theorem~5.7]{PR}. G\"ortz~\cite[Theorem~1.1]{Go} treated lattice chains, and Pappas, Rapoport and Smithling~\cite[\S2.4]{PRS} surveyed the framework. Louren\c{c}o, Richarz, Viehmann and Wedhorn~\cite[\S1]{LRVW} give moduli descriptions of $v$-sheaf local models and announce subsequent work on the scheme-theoretic structure of the corresponding moduli problems, as well as a companion paper on the minuscule case~\cite{LRVW2}.

\subsection{Outline of the proof}
Let $J_\mu$ be the ideal generated by the coefficients of $z^j$, for $j<\mu_{N-k+1}+\dots+\mu_N$, in the $k\times k$ minors of $z-X$. In Section~\ref{sec:gen} we show by elementary identities among minors that Weyman's generators generate $J_\mu$ over every field, and recall that the zero set of $J_\mu$ is $\Ob_\mu$. The main task is to prove that $J_\mu$ is radical.

In Section~\ref{sec:lin} we adjoin vectors $\psi_i$ to the matrix and consider the \Pl{} functions $\det(X^{a_1}\psi_{i_1},\dots,X^{a_N}\psi_{i_N})$. Modulo $J_\mu$ they satisfy the Tanisaki relations. We compute the dimension of each weight space of the quotient $E_\mu$ of an exterior power by these relations. The upper bound comes from a filtration, the lower bound from evaluating at a Jordan matrix. Together they show that every linear relation among \Pl{} functions over $\orb_\mu$ already holds modulo $J_\mu$.

Sections~\ref{sec:bs} and~\ref{sec:deg} take place in positive characteristic. We construct a Frobenius splitting on Bott--Samelson varieties and find a basis of \Pl{} coordinates for the sections of the determinant bundle over cyclic words. Lifting a form to a tower of such words and peeling off its layers, we show that the forms vanishing over a subword are generated by linear forms.

In Section~\ref{sec:bridge} we homogenize a function vanishing on $\orb_\mu$ and apply this result inside a long cyclic word. It follows that, in positive characteristic, every element of $I(\orb_\mu)$ is a combination of linear relations among \Pl{} functions plus a function vanishing on the nilpotent cone. The ideal of the nilpotent cone is radical by a Gr\"obner basis argument. Radicality of $J_\mu$ then passes to characteristic zero by spreading out.

In Section~\ref{sec:fm} we translate the \FMK{} bounds into bounds on minors. Comparing the Fitting ideals of two presentations of the cokernel of a frame shows that the action of $t$ on the cokernel satisfies the conditions of $J_\nu$ for a translate $\nu$ of $\lambda$. On suitable charts, radicality of $J_\nu$ gives $\FM_\lambda\subset\Gr_{\le\lambda}$.

All results are formalized in Lean~\cite{Repo}. Appendix~\ref{app:lean} describes the correspondence.

\section{Generators and points}\label{sec:gen}

\subsection{Notation}
Throughout, $\mu=(\mu_1\ge\mu_2\ge\dots\ge\mu_N\ge 0)$ is a partition of an integer $N\ge 1$, padded with zeros to length $N$. Put $D(r)=D_\mu(r)=\mu_{r+1}+\dots+\mu_N$ for $r\ge 0$, so that $D(0)=N$. If $c_q$ denotes the length of the $q$-th column of the Young diagram of $\mu$, then $D(r)=\sum_q\max(c_q-r,0)$. We also write $b(k)=b_\mu(k)=k-D(N-k)$ for $0\le k\le N$, an integer between $0$ and $k$.

Let $X=(x_{ab})$ be the generic $N\times N$ matrix over a field $K$ and $K[X]$ the polynomial ring in its entries. For a set $Y$ of $N\times N$ matrices over $K$ we write $I(Y)\subset K[X]$ for the ideal of polynomials vanishing on $Y$. The orbit $\orb_\mu$ consists of the matrices of Jordan type $\mu$, and $I(\orb_\mu)$ is the ideal of its reduced closure $\Ob_\mu$.

\begin{definition}\label{def:J}
The ideal $J_\mu\subset K[X]$ is generated by the coefficients of $z^j$, for $j<D(N-k)$, in all $k\times k$ minors of $z-X$, where $1\le k\le N$. An $N\times N$ matrix $A$ over a commutative ring \emph{satisfies the conditions of $J_\mu$} if every $k\times k$ minor of $z-A$ is divisible by $z^{D(N-k)}$.
\end{definition}

For $k=N$ the condition says that $\det(z-A)=z^N$. These generators go back to Tanisaki~\cite[p.~576]{Ta} and Eisenbud and Saltman~\cite[p.~195 and Theorem~3.2]{ES}; see also~\cite[Theorem~6.3]{Gr}.

For $0\le s\le k\le N$ let $W_{k,s}$ be the span of the coefficients of $z^{k-s}$ in the $k\times k$ minors of $z-X$, and put $W_{k,s}=0$ for $s>k$. These are the coefficients of Eisenbud and Saltman~\cite[p.~195]{ES}. Recall the spaces $V_{i,p}$ and the numbers $p_i=\mu_1+\dots+\mu_i-i+1$ from Section~\ref{sec:main}. Thus $p_i=b(N-i)+1$ whenever $D(i)>0$, and $J_\mu$ is generated by the spaces $W_{N-i,s}$ with $D(i)>0$ and $s\ge p_i$.

\subsection{Comparison of the generating sets}
The following two lemmas hold for any square matrix over any commutative ring, with ``lies in'' read as membership of all generators in a fixed ideal.

\begin{lemma}\label{lem:succ}
If $k<N$ and $s<k$, then $W_{k,s+1}$ lies in the ideal generated by $W_{k+1,s+1}$ and $W_{k,s}$.
\end{lemma}

\begin{proof}
Let $\Delta(r\mid c)$ be the minor of $z-X$ on rows $r=(r_1,\dots,r_k)$ and columns $c=(c_1,\dots,c_k)$, and choose an index $a$ outside $r$. Expand the minor $\Delta(a,r\mid a,c)$ along its first column:
\[
\Delta(a,r\mid a,c)=(z-x_{aa})\,\Delta(r\mid c)-\sum_{l=1}^k(-1)^l x_{r_la}\,\Delta(a,r^{(l)}\mid c),
\]
where $r^{(l)}$ omits $r_l$. Take the coefficient of $z^{k-s}$. On the left it lies in $W_{k+1,s+1}$. Every term on the right except the coefficient of $z^{k-s-1}$ in $\Delta(r\mid c)$ is a multiple of an element of $W_{k,s}$.
\end{proof}

\begin{lemma}\label{lem:incl}
For all $i\le N$ and all $p$, the families $\{V_{j,p}:j\le i\}$ and $\{W_{N-j,p}:j\le i\}$ generate the same ideal. Here $V_{j,p}=0$ for $j>p$.
\end{lemma}

\begin{proof}
Fix a set $F\subset\{1,\dots,N\}$ of rows and an injection $\gamma$ from $F$ into $\{1,\dots,N\}\setminus F$. Let $U$ be the set of indices outside $F\cup\gamma(F)$, and extend $\gamma$ by the identity on $U$. For $S\subset F\cup U$ let $m(S)$ be the minor of $X$ with rows $S$ and columns $\gamma(S)$, both taken in the increasing order of $S$. For $O,E\subset U$ put
\[
g_p(O,E)=\sum\bigl\{m(S):S\subset F\cup U,\ \abs S=p,\ F\cup O\subset S,\ S\cap E=\emptyset\bigr\}.
\]
Splitting according to membership of an index $e\in U$ gives $g_p(O,E)=g_p(O\cup\{e\},E)+g_p(O,E\cup\{e\})$. By induction on the size of $E$, respectively $O$,
\begin{equation}\label{eq:ie}
g_p(\emptyset,E)=\sum_{O\subset E}(-1)^{\abs O}g_p(O,\emptyset),\qquad g_p(O,\emptyset)=\sum_{E\subset O}(-1)^{\abs E}g_p(\emptyset,E).
\end{equation}

Consider the minor of $z-X$ on the rows $T=(F\cup U)\setminus E$ and the columns $\gamma(T)$. Its size is $k=N-\abs F-\abs E$, and $z$ occurs exactly on the diagonal positions indexed by $T\setminus F$. Expanding multilinearly, the coefficient of $z^{k-p}$ is $(-1)^p g_p(\emptyset,E)$ for $p\le k$, and $g_p(\emptyset,E)=0$ for $p>k$. Conversely, every nonzero minor of $z-X$ with row set $T$ and column set $T'$ arises in this way up to sign, with $F=T\setminus T'$, $\gamma$ a bijection onto $T'\setminus T$ and $E=U\setminus T$. Hence the elements $g_p(\emptyset,E)$ with $\abs F+\abs E=j$ span $W_{N-j,p}$.

Likewise, $g_p(O,\emptyset)$ equals $v^{(p)}_{P,Q}$ up to sign for $P=F\cup O$ and $Q=\gamma(F)\cup O$, since the sign relating the two orders of rows and columns does not depend on the added indices. Every pair $(P,Q)$ arises with $F=P\setminus Q$ and $O=P\cap Q$. Hence the elements $g_p(O,\emptyset)$ with $\abs F+\abs O=j$ span $V_{j,p}$. The claim follows from~\eqref{eq:ie}.
\end{proof}

In characteristic zero Weyman identified $V_{i,p}$ with $W_{N-i,p}$~\cite[Remark~4.3]{We89}; see also~\cite[\S6]{Gr}. The inclusion $V_{i-1,p}\subset V_{i,p}$ is obtained in~\cite[\S1, Remark~(b)]{W02} through a factor $p-i+1$. On the diagonal matrices, a cumulative comparison of the same kind, by induction on $i$, is carried out in the proof of~\cite[Proposition~5.4.5]{KLMW}. Our comparison involves no division.

\begin{proposition}\label{prop:gen}
Over every field $K$, Weyman's generators generate the ideal $J_\mu$.
\end{proposition}

\begin{proof}
Let $J'$ be the ideal generated by Weyman's generators. If $D(i)>0$, then $\mu_1,\dots,\mu_i\ge 1$, so $1\le p_j\le p_i$ for $j\le i$. By Lemma~\ref{lem:incl}, $V_{0,p}$ lies in the ideal generated by $W_{N,p}$, and for each listed $i\ge 1$ the space $V_{i,p_i}$ lies in the ideal generated by the $W_{N-j,p_i}$ with $j\le i$. All of these lie in $J_\mu$, so $J'\subset J_\mu$.

Conversely we show by induction on $i$, for $D(i)>0$, that $W_{N-i,s}\subset J'$ for all $s\ge p_i$. For $i=0$ apply Lemma~\ref{lem:incl}. Let $i\ge 1$. By induction $W_{N-j,s}\subset J'$ for $j<i$ and $s\ge p_i$. We induct on $s$. If $s>p_i$, Lemma~\ref{lem:succ} applies with $k=N-i$. Now let $s=p_i$ and assume $p_i\le N-i$, since otherwise there is nothing to prove. If $i\le p_i$, then $V_{i,p_i}$ is listed, and Lemma~\ref{lem:incl} gives $W_{N-i,p_i}\subset J'$ because the $V_{j,p_i}$ with $j<i$ already lie in $J'$.

Finally suppose $p=p_i<i$. Then $\mu_1+\dots+\mu_i=p+i-1$. If $\mu_{p+1}\ge 2$, the first $p$ parts would contribute at least $2p$ and the remaining $i-p$ parts at least $i-p$, which is too much. So $\mu_{p+1}=\dots=\mu_i=1$ and $p_p=p$. As $p<i\le N-p$, the space $V_{p,p}$ is listed. It is spanned by all $p\times p$ minors of $X$, and every generator of $W_{N-i,p}$ is a sum of such minors up to sign.
\end{proof}

\subsection{The zero set}

\begin{lemma}\label{lem:points}
Let $K$ be algebraically closed. Then $I(\orb_\mu)$ is the radical of $J_\mu$.
\end{lemma}

\begin{proof}
Let $A$ be a matrix over $K$ satisfying the conditions of $J_\mu$. Then $\det(z-A)=z^N$, so $A$ is nilpotent; let $\nu_1\ge\nu_2\ge\cdots$ be the sizes of its Jordan blocks. For a single Jordan block of size $n$, the matrix $z-A$ is equivalent over $K[z]$ to $\operatorname{diag}(z^n,1,\dots,1)$. The divisibility of all $k\times k$ minors by a power of $z$ is invariant under equivalence, so $z^{D_\nu(N-k)}$ is the greatest common divisor of the $k\times k$ minors of $z-A$. Thus $A$ satisfies the conditions of $J_\mu$ if and only if $D_\nu(r)\ge D_\mu(r)$ for all $r$, that is, if and only if $\mu$ dominates $\nu$. By the standard duality between the dominance order on a partition and on its conjugate, this is equivalent to $\sum_l\max(\nu_l-j,0)\le\sum_l\max(\mu_l-j,0)$ for all $j$, that is, to $\rk A^j\le\rk A_0^j$ for all $j$, where $A_0\in\orb_\mu$ (\lean{AlgLib/\allowbreak{}Chains}, \lean{AlgLib/\allowbreak{}Points}).

The set $\orb_\mu$ is the conjugacy class of $A_0$. By the classical description of nilpotent orbit closures, available in the Tau Ceti library~\cite{TauCeti}, a matrix $A$ lies in the zero set of $I(\orb_\mu)$ if and only if $\rk A^j\le\rk A_0^j$ for all $j$. Hence $J_\mu$ and $I(\orb_\mu)$ have the same zero set, and the Nullstellensatz gives the claim. That these conditions cut out $\Ob_\mu$ set-theoretically is due to Tanisaki~\cite[Lemma~1]{Ta}.
\end{proof}

\section{Linear relations among \Pl{} functions}\label{sec:lin}

\subsection{\Pl{} functions and the module $E_\mu$}
Fix $d\ge 0$. The \emph{frame space} is the affine space of tuples $(A,\psi_0,\dots,\psi_{d-1})$ consisting of an $N\times N$ matrix $A$ and vectors $\psi_i\in K^N$. Let $K[X,\psi]$ be its coordinate ring. For a tuple $\mathbf y=((i_1,a_1),\dots,(i_N,a_N))$ of pairs with $0\le i_k<d$ and $a_k\ge 0$, the \emph{\Pl{} function} is
\[
[\mathbf y]=\det\bigl(X^{a_1}\psi_{i_1},\dots,X^{a_N}\psi_{i_N}\bigr)\in K[X,\psi].
\]
The aim of this section is the following statement.

\begin{proposition}\label{prop:lin}
Let $K$ be algebraically closed. Every linear combination of \Pl{} functions that vanishes at all points $(A,\psi)$ with $A\in\orb_\mu$ lies in the ideal $J_\mu K[X,\psi]$.
\end{proposition}

In this section we index the rows and columns of Young diagrams from $0$. For a Young diagram $\nu$ let $\nu(r)$ be the length of row $r$, $c_\nu(q)$ the length of column $q$, and $D_\nu(r)=\sum_{r'\ge r}\nu(r')$. We identify $\mu$ with its diagram.

Let $W$ be a $K$-vector space with basis $(w_i)_{i\in\Lambda}$, which we call \emph{letters}, and put $W[t]=W\otimes K[t]$. Fix a number $n$ of factors. For a tuple $\ell=(\ell_1,\dots,\ell_n)$ of letters let $\theta_\ell\colon K[x_1,\dots,x_n]\to\bigwedge^nW[t]$ be the linear map sending $x_1^{a_1}\cdots x_n^{a_n}$ to $t^{a_1}w_{\ell_1}\wedge\dots\wedge t^{a_n}w_{\ell_n}$. For $S\subset\{1,\dots,n\}$ let $e_s(S)$ be the elementary symmetric polynomial of degree $s$ in the variables $x_p$, $p\in S$.

\begin{definition}\label{def:E}
Let $\nu$ be a Young diagram with $n$ cells. The \emph{Tanisaki relations} of $\nu$ are the elements $\theta_\ell\bigl(e_s(S)\,x^a\bigr)$ for all tuples $\ell$, monomials $x^a$, sets $S$ and integers $s>\abs S-D_\nu(n-\abs S)$. The module $E_\nu(W)$ is the quotient of $\bigwedge^nW[t]$ by their span. For a multiset $\alpha$ of $n$ letters, the \emph{weight space} $E_\nu(W)_\alpha$ is spanned by the images of the wedges in which the letters form the multiset $\alpha$.
\end{definition}

These are the relations of Tanisaki~\cite[p.~577]{Ta}, imposed on every tuple of basis vectors.

\begin{lemma}\label{lem:rels}
Let $A$ be an $N\times N$ matrix over a commutative $K$-algebra $R$ that satisfies the conditions of $J_\mu$, and let $\psi_i\in R^N$. Then the map sending $t^{a_1}w_{i_1}\wedge\dots\wedge t^{a_N}w_{i_N}$ to $\det(A^{a_1}\psi_{i_1},\dots,A^{a_N}\psi_{i_N})$ kills the Tanisaki relations of $\mu$.
\end{lemma}

\begin{proof}
Put $v_p=A^{a_p}\psi_{\ell_p}$, $k=\abs S$, and consider the determinant of the vectors $(z-A)v_p$ for $p\in S$ and $v_p$ for $p\notin S$. By the Cauchy--Binet formula it is a combination of $k\times k$ minors of $z-A$, hence divisible by $z^{D(N-k)}$. Expanding multilinearly, its coefficient of $z^{k-s}$ is $(-1)^s$ times the image of $\theta_\ell(e_s(S)x^a)$.
\end{proof}

\begin{definition}\label{def:dim}
For a Young diagram $\nu$ and a set $I$ of its columns, let $\nu\setminus I$ be the diagram obtained by removing, for each $q\in I$, one cell from the end of the last row of column $q$. For a finite sequence $(j,\alpha')$ of nonnegative integers put
\[
\delta(\nu;(j,\alpha'))=\sum_{I}\delta(\nu\setminus I;\alpha'),
\]
the sum running over all sets $I$ of $j$ columns of $\nu$, and put $\delta(\nu;())=1$ if $\nu$ is empty and $0$ otherwise.
\end{definition}

Thus $\nu\setminus I$ has column lengths $c_\nu(q)-[q\in I]$, rearranged, and $D_{\nu\setminus I}(r)=D_\nu(r)-\abs{\{q\in I:c_\nu(q)>r\}}$. For a weight $\alpha$ we write $\delta(\nu;\alpha)$ for the value at the sequence of multiplicities of the letters in some fixed order.

\begin{theorem}\label{thm:dim}
Over every field $K$, for every partition $\mu$ of $N$ and every weight $\alpha$, the space $E_\mu(W)_\alpha$ is finite dimensional of dimension $\delta(\mu;\alpha)$.
\end{theorem}

\begin{remark}\label{rem:dim}
For multilinear weights, $E_\mu(W)_\alpha$ is the Tanisaki ring, whose dimension was computed by De Concini and Procesi~\cite[\S3.4]{DCP} and Tanisaki~\cite[Theorem~1]{Ta}. Over $\Q$, Garsia and Procesi obtained the recursion of Definition~\ref{def:dim} for the dimension of the part of this ring that is antisymmetric in $j$ variables~\cite[(6.13)]{GP}. Over $\C$, Brundan and Ostrik identify the anti-invariants of the Tanisaki ring under a Young subgroup with the cohomology of a Spaltenstein variety, and assemble these spaces into the image of the Tanisaki ring under a signed Schur functor~\cite[Theorem~1.2 and~(1.10)]{BO}. They present that cohomology by a different set of relations~\cite[(1.4), (1.5)]{BO}. Their algebra is free over $\Z$ with a basis indexed by tableaux in which each entry occupies distinct columns~\cite[Theorem~3.2 and Remark~5.4]{BO}, and the number of such tableaux obeys the recursion of Definition~\ref{def:dim}~\cite[Proposition~2.1 and Definition~2.2]{BO}. Freitas and Mukhin introduce deformations of the Tanisaki relations over $\C$, in which evaluation parameters attached to the columns of the diagram replace zero, that preserve the dimension~\cite[\S4.3 and Theorem~5.3]{FrM}, and identify the images of the deformed modules under affine Schur--Weyl duality with duals of local Weyl modules~\cite[Corollary~5.9]{FrM}.
\end{remark}

\subsection{The upper bound}
We adapt the filtration of Garsia and Procesi for antisymmetric parts~\cite[\S6]{GP}, in the form given by Griffin~\cite[\S4.1]{Gr}, and iterate it over all letters. Identity~\eqref{eq:trade}, Lemma~\ref{lem:peel} and the inductive step of Lemma~\ref{lem:upper} correspond to~\cite[Lemma~6.1, (6.39) and Proposition~6.5]{GP} and to~\cite[Lemmas~4.8 and~4.9]{Gr}. Fix a diagram $\nu$ with $n$ cells and a tuple $\ell$ of letters. Call a linear map $\theta\colon K[x_1,\dots,x_n]\to V$ \emph{admissible for $\nu$} if it kills the Tanisaki relations of $\nu$ and the relations of the exterior power among variables carrying the same letter.

For $p\notin C$, iterating $x_p\,e_s(C)=e_{s+1}(C\cup\{p\})-e_{s+1}(C)$ gives
\begin{equation}\label{eq:trade}
(-1)^ix_p^i\,e_s(C)=e_{s+i}(C)-\sum_{g=0}^{i-1}(-1)^gx_p^g\,e_{s+i-g}(C\cup\{p\}).
\end{equation}
Taking $C$ to be the complement of $p$ and $s=0$, we see that $\theta(x^a)=0$ whenever some $a_p\ge\nu(0)$: the first term has index at least $\nu(0)>(n-1)-D_\nu(1)$ and the others have positive index.

\begin{lemma}\label{lem:peel}
Let $\theta$ be admissible for $\nu$, let $Z$ be a set of variables on which the exponents $a_p$ are distinct columns of $\nu$, and put $I=\{a_p:p\in Z\}$. Let $S$ be disjoint from $Z$, $r=n-\abs Z-\abs S$, and $s>\abs S-D_{\nu\setminus I}(r)$. Put $C=S\cup\{p\in Z:c_\nu(a_p)>r\}$. Then $\theta(e_s(C)x^a)=0$.
\end{lemma}

\begin{proof}
Let $P=Z\setminus C$. Each $p\in P$ has $a_p\ge\nu(r)$, and $s>\abs C-D_\nu(r)$. We claim more generally: if $C$ and $P$ are disjoint, $a_p\ge\nu(r)$ for $p\in P$, $\abs C+\abs P+v+r=n$, $G\ge v\,\nu(r)$ and $s>\abs C+G-D_\nu(r)$, then $\theta(e_s(C)x^a)=0$. Induct on $\abs P$. If $P$ is empty, this is a Tanisaki relation because $D_\nu(r+v)\ge D_\nu(r)-v\,\nu(r)$. Otherwise pick $p\in P$ and apply~\eqref{eq:trade} with $i=a_p$. The first term is covered by the claim with $(v+1,G+i,s+i)$, and each remaining term, in which $p$ joins $C$, by the claim with index $s+i-g\ge s+1$.
\end{proof}

\begin{lemma}\label{lem:upper}
If $\theta$ is admissible for $\nu$, its image is spanned by at most $\delta(\nu;\alpha)$ vectors, where $\alpha$ is the weight of $\ell$.
\end{lemma}

\begin{proof}
Induct on the number of letters. If there are none, $n=0$ and the image is spanned by one vector. Otherwise let $Z$ be the set of $j$ variables carrying the first letter. Every nonzero $\theta(x^a)$ has, up to sign, the form $\theta(f x^I)$, where $I$ is a set of $j$ columns of $\nu$, $x^I$ places the exponents $I$ on $Z$ in a fixed order, and $f$ involves only the other variables. Let $F_{>m}$ be spanned by the $\theta(fx^{I'})$ with $\sum I'>m$. Fix $I$ with $\sum I=m$. Modulo $F_{>m}$, the map $f\mapsto\theta(fx^I)$ is admissible for $\nu\setminus I$: in the notation of Lemma~\ref{lem:peel}, $\theta(e_s(C)fx^I)=0$, and $e_s(C)-e_s(S)$ is a sum of terms of positive degree in the variables of $Z$. By induction the vectors $\theta(fx^I)$ span at most $\delta(\nu\setminus I;\alpha')$ dimensions modulo $F_{>m}$. Summing over $I$ gives the bound.
\end{proof}

\subsection{The lower bound}
Let $K^\mu$ have basis $u_{(r,q)}$ indexed by the cells of $\mu$, and put $u_{(r,q)}=0$ outside $\mu$. Let $A_\mu$ be the Jordan matrix with $A_\mu u_{(r,q)}=u_{(r,q+1)}$. For each letter $w$ let $\psi_w$ be a generic vector in $K^\mu$, and let $R_\mu=K[\psi]$ be the polynomial ring in their coordinates. For an $N$-tuple $\mathbf y$ whose entries are either \emph{free}, of the form $t^aw$, or \emph{frozen}, of the form $(r,q)$, let $\Psi(\mathbf y)\in R_\mu$ be the determinant of the vectors $A_\mu^a\psi_w$ and $u_{(r,q)}$.

A \emph{move} is a pair $(r,k)$ of nonnegative integers; applied to $t^aw$ it gives the cell $(r,a+k)$. For a letter $w$ and a multiset $M$ of moves, let $T_{w,M}$ be the operator on $R_\mu$ that substitutes $\psi_w\mapsto\sum_{(r,k)}\sigma_{(r,k)}u_{(r,k)}$, the sum running over the distinct elements of $M$ and the $\sigma_{(r,k)}$ being auxiliary variables, and then takes the coefficient of the monomial $\prod_{(r,k)\in M}\sigma_{(r,k)}$. Expanding the determinant,
\[
T_{w,M}\Psi(\mathbf y)=\sum\Psi(\mathbf y'),
\]
where the sum runs over all ways of distributing the elements of $M$ over the free entries of $\mathbf y$ with letter $w$, one each (\lean{AlgLib/\allowbreak{}Eval}). Each distribution is counted once, so when $M$ consists of repeated copies of one move this is a divided power.

Let $\nu\subset\mu$ be a diagram and $I$ a set of columns of $\nu$. For $i\in I$ let $\rho(i)=c_\nu(i)-1$ be the last row of column $i$. Assign to the elements of $I$ with a common value $r$ of $\rho$, in increasing order, the last cells of row $r$ of $\nu$, and let $\beta(i)$ be the column of the cell assigned to $i$. The cells $(\rho(i),\beta(i))$ are exactly those of $\nu$ outside $\nu\setminus I$. Let $M_I$ be the multiset of moves $(\rho(i),\beta(i)-i)$, $i\in I$. Order finite sets of nonnegative integers first by their sum and then colexicographically, comparing largest elements first.

\begin{lemma}\label{lem:match}
Let $I'$ be a set of $\abs I$ nonnegative integers and suppose the moves of $M_I$ are distributed over $I'$ so that the resulting cells are distinct and lie in $\nu$. If $I'$ is not smaller than $I$, then $I'=I$ and each $i$ receives the move $(\rho(i),\beta(i)-i)$.
\end{lemma}

\begin{proof}
The sum of the columns of the resulting cells exceeds $\sum I'$ by the total shift of $M_I$, which is independent of $I'$. In each row the canonical cells are the rightmost ones, and both configurations use each row equally often. Hence if the resulting set of cells differs from the canonical one, then $\sum I'<\sum I$.

Assume the two sets of cells agree, so that $\sum I'=\sum I$. For $i<j$ in $I$ we have $\beta(i)<\beta(j)$; if $\rho(i)=\rho(j)$ then $\beta(j)-j\le\beta(i)-i$, and otherwise $\beta(i)<\nu(\rho(i))\le j$. Let $i=\max I$ and consider an element $a\in I'$ receiving the move of some $k\in I$ and landing in the cell of some $j\in I$, so that $a=\beta(j)-(\beta(k)-k)$ and $\rho(j)=\rho(k)$. If $\rho(k)\ne\rho(i)$, then $a\le\beta(j)<i$. If $\rho(k)=\rho(i)$, then $\beta(j)\le\beta(i)$ and $\beta(k)-k\ge\beta(i)-i$, so $a\le i$ with equality only if $j=i$ and the move is that of $i$. Thus if $i\notin I'$, then $I'$ is colexicographically smaller. Otherwise $i$ receives its own move, and we remove it and repeat.
\end{proof}

\begin{lemma}\label{lem:lower}
Over every field, for every tuple $\ell$ of $N$ letters of weight $\alpha$, the values $\Psi(t^{a_1}w_{\ell_1},\dots,t^{a_N}w_{\ell_N})$ include $\delta(\mu;\alpha)$ linearly independent ones.
\end{lemma}

\begin{proof}
More generally, let $\nu\subset\mu$, let the positions outside a set of size $\abs\nu$ be frozen on the cells of $\mu\setminus\nu$, and let the remaining positions carry free letters of weight $\alpha$. We find $\delta(\nu;\alpha)$ independent values by induction on the number of letters. With no letters left, the single value is $\pm1$.

Otherwise let $w$ be the first letter, of multiplicity $j$. For each set $I$ of $j$ columns of $\nu$, consider the tuples in which the positions of $w$ carry the exponents $I$, and let $T_I=T_{w,M_I}$. A term of $T_I\Psi(\mathbf y)$ survives only if the new cells are distinct and lie in $\nu$. By Lemma~\ref{lem:match}, if $I'$ is the set of exponents of $\mathbf y$ and $I$ precedes $I'$, then $T_I\Psi(\mathbf y)=0$; if $I'=I$, then $T_I\Psi(\mathbf y)$ is the value of the tuple in which the positions of $w$ are frozen on the cells of $\nu$ outside $\nu\setminus I$. By induction choose, for each $I$, tuples with exponents $I$ whose images under $T_I$ are $\delta(\nu\setminus I;\alpha')$ independent vectors. The union of these families is independent: in a linear relation, apply $T_I$ for the smallest $I$ involved.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dim}]
The upper bound is Lemma~\ref{lem:upper}. For the lower bound, $A_\mu$ has Jordan type $\mu$ and satisfies the conditions of $J_\mu$ by the computation in the proof of Lemma~\ref{lem:points}. By Lemma~\ref{lem:rels}, $\Psi$ induces a linear map on $E_\mu(W)$, and Lemma~\ref{lem:lower} applies.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:lin}]
Let $W$ have basis $w_0,\dots,w_{d-1}$. Let $\Phi$ be the map from $\bigwedge^NW[t]$ to $K[X,\psi]/J_\mu K[X,\psi]$ given by the \Pl{} functions, which factors through $E_\mu(W)$ by Lemma~\ref{lem:rels}. Specializing $X$ to $A_\mu$ kills $J_\mu K[X,\psi]$ by Lemma~\ref{lem:points}, so $\Psi$ factors through the image of $\Phi$. The value of $\Psi$ on a wedge of weight $\alpha$ is multihomogeneous of multidegree $\alpha$ in the vectors $\psi_i$, so the images of different weights under $\Psi$ are independent. In each weight the image of $\Phi$ has dimension at most $\delta(\mu;\alpha)$ by Lemma~\ref{lem:upper} and the image of $\Psi$ at least that by Lemma~\ref{lem:lower}. Hence $\Phi$ and $\Psi$ have the same kernel (\lean{AlgLib/\allowbreak{}Compare}). If a combination of \Pl{} functions vanishes over $\orb_\mu$, its specialization at $X=A_\mu$ vanishes at every point and is therefore zero, so the combination lies in $J_\mu K[X,\psi]$.
\end{proof}

\section{Sections on Bott--Samelson varieties}\label{sec:bs}

In Sections~\ref{sec:bs} and~\ref{sec:deg} the field $K$ is algebraically closed of characteristic $p>0$ and $d\ge 2$. We work throughout with points over $K$ and with functions on tuples of group elements. The geometric language below serves only as a guide; the formal development is purely algebraic. Several facts proved in this section are classical: the Frobenius splitting of Bott--Samelson varieties introduced by Mehta and Ramanathan~\cite{MR}, which we cite through~\cite[\S3]{CFL} and~\cite[Introduction]{Ma}, and the Demazure character formula, surjectivity of restriction and cohomology vanishing in every characteristic~\cite[Lemma~137 and Theorem~5]{Ma}. We include the direct arguments used in the formalization and summarize the routine verifications.

\subsection{Words and \Pl{} coordinates}
Index the standard topological basis of $K((t))^d$ by integers $y$, so that $t\,e_y=e_{y+d}$, and let $E_i$ be the space spanned by the $e_y$ with $y\ge i$. A \emph{word} is a finite sequence $w=(i_1,\dots,i_n)$ of \emph{letters} $i_k\in\{0,\dots,d-1\}$. To each letter $i$ we attach a copy of $\SL_2(K)$ acting on every pair $(e_l,e_{l-1})$ with $l\equiv i\pmod d$, in that order, and trivially elsewhere. Thus upper triangular matrices preserve every $E_j$, and every element of this copy preserves $E_j$ whenever $j\not\equiv i\pmod d$. The \emph{cyclic word} of length $n$ is $w_n=(n-1,n-2,\dots,1,0)$, with letters read modulo $d$.

A \emph{point} of a word $w$ is a tuple $\mathbf g=(g_1,\dots,g_n)$ in $\SL_2(K)^n$. We write $g_w$ for the product $g_1\cdots g_n$ of the corresponding operators and call $g_wE_0$ the \emph{endpoint} of $\mathbf g$. The word $w$ \emph{reaches} a subspace $L$ if $L=g_wE_0$ for some point.

For a finite set $\Delta\subset\Z$ with equally many negative and nonnegative elements, let $S(\Delta)$ be the symmetric difference of $\Delta$ and $\{y\ge 0\}$. The \emph{\Pl{} coordinate} $x_\Delta(\mathbf g)$ is the coefficient of the semi-infinite wedge $\bigwedge_{y\in S(\Delta)}e_y$ in $g_w(e_0\wedge e_1\wedge\cdots)$. Concretely, choose $R$ large compared with $n$ and compute the minor of $g_w$ on the rows $S(\Delta)\cap(-\infty,R)$ and the columns $0,\dots,R-1$. For points of subwords of $w_n$ we take $R=4(n+1)$ and set $x_\Delta=0$ unless $\Delta\subset[-R/2,R/2)$. A polynomial $f$ in variables $x_\Delta$ \emph{vanishes on} $w$ if $f((x_\Delta(\mathbf g))_\Delta)=0$ at every point of $w$.

For the same $\Delta$ and a letter $i$, put
\[
\pr{\Delta}{\alpha_i^\vee}=[i\equiv 0]-\sum_{y\in\Delta}\operatorname{sgn}(y)\bigl([y\equiv i]-[y+1\equiv i]\bigr),
\]
where congruences are modulo $d$, brackets denote indicators, and $\operatorname{sgn}(y)$ is $1$ for $y\ge 0$ and $-1$ for $y<0$. This is the weight of $\bigwedge_{S(\Delta)}e_y$ for the diagonal torus of the $i$-th copy of $\SL_2$.

\subsection{Groups and the Fock space}
Let $\mathcal I$ be the group of invertible $d$-periodic matrices $(g_{rc})_{r,c\in\Z}$ with $g_{rc}=0$ for $r<c$, the Iwahori subgroup preserving every $E_j$. Let $\mathcal P_i$ be the minimal parabolic subgroup in which additionally the entries with $c=r+1\equiv i$ may be nonzero. To lift the action on semi-infinite wedges we extend these groups by scalars. Let $\mathcal B=\mathcal I\times K^\times$ and $\mathcal Q_i=\mathcal P_i\times K^\times$. The scalar of $(g,\lambda)\in\mathcal B$ is thought of as the action on $\det E_0$, and the scalar of an element of $\mathcal Q_i$ as the action on $\det E_a$, where $a=a(i)$ is $1$ if $i\equiv 0$ and $0$ otherwise, so that $\mathcal P_i$ preserves $E_a$. Accordingly $\mathcal B$ embeds in $\mathcal Q_i$ by $(g,\lambda)\mapsto(g,\lambda\prod_{0\le y<a}g_{yy}^{-1})$, and $\SL_2$ embeds in $\mathcal Q_i$ with scalar $1$.

Let $\chi(g,\lambda)=\lambda$ and $\omega_c(g,\lambda)=\lambda\prod_{0\le y<c}g_{yy}^{-1}$ for $0\le c<d$, the weight of $\det E_c$, and put $\rho=\prod_{c=0}^{d-1}\omega_c$. On an upper triangular element $\left(\begin{smallmatrix}s&*\\0&s^{-1}\end{smallmatrix}\right)$ of the $i$-th copy of $\SL_2$ we have $\chi=s^{[i\equiv 0]}$ and $\rho=s$. Every element of $\mathcal Q_i$ is a product of an element of $\SL_2$ and one of $\mathcal B$, and $\SL_2\cap\mathcal B$ is the upper triangular group. By the Levi decomposition, $\mathcal B$ is generated by the unipotent radical of $\mathcal P_i$, on which $\chi$ and $\rho$ are trivial, the diagonal elements together with the scalars, and the upper triangular elements of the $i$-th $\SL_2$. Moreover one can write $bs=s'b'$ for $b\in\mathcal B$ and $s\in\SL_2$ with $s'$ and $b'$ depending regularly on $(b,s)$ (\lean{LatLib/\allowbreak{}IMat}, \lean{LatLib/\allowbreak{}Groups}, \lean{LatLib/\allowbreak{}Levi}, \lean{LatLib/\allowbreak{}Extended}, \lean{LatLib/\allowbreak{}Decomposition}, \lean{LatLib/\allowbreak{}Regular}).

Let $\mathcal F$ be the vector space with basis $(v_\Delta)$ indexed by all finite sets $\Delta\subset\Z$, standing for the wedges $\bigwedge_{S(\Delta)}e_y$ of every charge. For $(g,\lambda)\in\mathcal Q_i$ and a cut $h\ge a$ above all elements of $\Delta$ and $\Delta'$ such that $\mathcal P_i$ preserves $E_h$, put
\[
\pr{v_{\Delta'}^*}{(g,\lambda)v_\Delta}=\frac{\lambda}{\det\bigl(g|_{E_a/E_h}\bigr)}\det\bigl(g_{rc}\bigr)_{r\in S(\Delta')\cap(-\infty,h),\ c\in S(\Delta)\cap(-\infty,h)}.
\]
This does not depend on $h$. The Cauchy--Binet formula shows that it defines an action of $\mathcal Q_i$ on $\mathcal F$, and the actions of different $\mathcal Q_i$ agree on $\mathcal B$. The vector $v_\emptyset$ is an eigenvector of $\mathcal B$ with character $\chi$, the wedge of charge $c$ spanning $\det E_c$ has weight $\omega_c$, the coordinate $v_\Delta^*$ has weight $\pr{\Delta}{\alpha_i^\vee}$ under the torus of the $i$-th $\SL_2$, and each $\SL_2$ acts locally finitely and polynomially, and preserves the finite dimensional span of the coordinates $v_\Delta^*$ with $\Delta$ inside a fixed window. Along a point of a word, $v_\Delta^*(g_wv_\emptyset)=x_\Delta(\mathbf g)$. We embed all $\mathcal Q_i$ in the product of the group of periodic matrices with $\GL(\mathcal F)$, so that products of elements of different parabolics make sense (\lean{LatLib/\allowbreak{}Coefficients}, \lean{LatLib/\allowbreak{}FockAction}, \lean{LatLib/\allowbreak{}FockCoords}, \lean{LatLib/\allowbreak{}Fock}, \lean{LatLib/\allowbreak{}Assemble}).

\subsection{Sections}

\begin{definition}\label{def:sec}
Let $w=(i_1,\dots,i_n)$ be a word and $\mathbf t=(t_1,\dots,t_n)$ a tuple of nonnegative integers. A \emph{section} on $Z(w)$ of multidegree $\mathbf t$ is a function $F\colon\mathcal Q_{i_1}\times\dots\times\mathcal Q_{i_n}\to K$ such that
\[
F(\dots,g_kb,g_{k+1},\dots)=\chi(b)^{t_k}F(\dots,g_k,bg_{k+1},\dots),\]\[F(\dots,g_nb)=\chi(b)^{t_n}F(\dots,g_n)
\]
for all $b\in\mathcal B$, and whose restriction to $\SL_2(K)^n$ is a polynomial in the matrix entries. We write $H^0(w,\mathbf t)$ for the space of these restrictions, and $H^0(w)$ when $t_n=1$ and all other $t_k$ vanish.
\end{definition}

Geometrically, $Z(w)=\mathcal Q_{i_1}\times^{\mathcal B}\dots\times^{\mathcal B}\mathcal Q_{i_n}/\mathcal B$ and $H^0(w,\mathbf t)$ is the space of sections of $\bigotimes_k\mathcal L_k^{\otimes t_k}$, where $\mathcal L_k$ is the determinant bundle pulled back from the endpoint after $k$ steps. We also allow, in the last position, an additional factor $\rho(b)^r$.

\begin{lemma}\label{lem:good}
\begin{enumerate}
\item A section is determined by its restriction to $\SL_2(K)^n$, the space $H^0(w,\mathbf t)$ is finite dimensional, and $\mathcal B$ acts on it by translation, with regular matrix coefficients.
\item For each $k$, the coordinate $x_\Delta$ of the endpoint after $k$ steps lies in $H^0(w,\mathbf t)$ for $t_k=1$ and all other entries zero. Products of sections are sections for the sum of the multidegrees, and fixing the first entries of a section gives a section on the remaining word.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Induct on $n$. For a section $F$ on $(i,w')$ and $s\in\SL_2$, the slice $F_s=F(s,\cdot)$ is a section on $w'$, and $F_{su}=u\cdot F_s$ for upper triangular $u$, where $(b\cdot G)(\mathbf g)=\chi(b)^{t_1}G(bg_1,g_2,\dots)$. Despite the notation this is a right action: $(bc)\cdot G=c\cdot(b\cdot G)$. By the regular decomposition $bs=s'b'$, the translate of $F$ by $b$ is again a section and depends regularly on $b$. Conversely, every polynomial family of sections on $w'$ with this equivariance extends to a section on $(i,w')$. Cover $\SL_2/\{\text{upper triangular}\}\cong\PP^1$ by the charts $y(z)=\left(\begin{smallmatrix}1&0\\z&1\end{smallmatrix}\right)$ and $y_\infty(z')=\left(\begin{smallmatrix}z'&-1\\1&0\end{smallmatrix}\right)$, related by $y_\infty(1/z)=y(z)\beta(z)$ with $\beta(z)=\left(\begin{smallmatrix}1/z&-1\\0&z\end{smallmatrix}\right)$. The map $F\mapsto F_{y(z)}$ embeds $H^0(w,\mathbf t)$ in the space of polynomials $P(z)$ with coefficients in the finite dimensional space $M=H^0(w',\mathbf t')$ for which $\beta(z)\cdot P(z)$ is a polynomial in $1/z$. Since $P(z)=\beta(z)^{-1}\cdot(\beta(z)\cdot P(z))$, the degree of $P$ is bounded in terms of the Laurent polynomial $z\mapsto\beta(z)^{-1}|_M$, so the space is finite dimensional (\lean{BundleLib/\allowbreak{}Good}).

(2) The function $(g_1,\dots,g_n)\mapsto\ell(g_1\cdots g_kv_\emptyset)$ is a section for every linear form $\ell$ on $\mathcal F$, since $v_\emptyset$ has weight $\chi$ and the action is locally finite. The other properties are immediate (\lean{AlgLib/\allowbreak{}Secs}, \lean{AlgLib/\allowbreak{}Coords}).
\end{proof}

\subsection{A dimension bound}

\begin{lemma}\label{lem:bound}
We have $\dim H^0((i))\le 1+\pr{\emptyset}{\alpha_i^\vee}$. If $w$ is nonempty and the coordinates $x_\Delta$, $\Delta\in\mathcal D$, form a basis of $H^0(w)$, then
\[
\dim H^0((i,w))\le\sum_{\Delta\in\mathcal D}\bigl(1+\pr{\Delta}{\alpha_i^\vee}\bigr).
\]
\end{lemma}

\begin{proof}
A vector bundle on $\PP^1$ with fibre $M$ is given by a transition operator $T\colon M\to M[z,z^{-1}]$, extended $K[z,z^{-1}]$-linearly. Its sections are the $P\in M[z]$ with $TP\in M[z^{-1}]$, and $H^1$ is the quotient of $M[z,z^{-1}]$ by $T(M[z])+M[z^{-1}]$. For $T=z^{-e}$ the dimension of the space of sections is $\max(0,e+1)$, which gives the first claim.

Let $M=H^0(w)$ and $T(m)=\beta(z)\cdot m$. By the proof of Lemma~\ref{lem:good} it suffices to bound the sections of $T$.

\emph{Vanishing.} Every linear form $\ell$ on $\mathcal F$ defines a section $s\mapsto(\ell\circ s)|_{Z(w)}$ of this bundle. Since the $x_\Delta$ span $M$, evaluation of sections at infinity is surjective. Then $H^1=0$: if $TP=m+\sum_{j<0}m_jz^j$ for a section $P$, then $mz^k=T(z^kP)-\sum_{j<0}m_jz^{j+k}$ lies in $T(M[z])+M[z^{-1}]$ by induction on $k$.

\emph{Triangularity.} The basis vector $x_\Delta$ is an eigenvector of $\operatorname{diag}(s,s^{-1})$ with weight $e_\Delta=\pr{\Delta}{\alpha_i^\vee}$. For $u(c)=\left(\begin{smallmatrix}1&c\\0&1\end{smallmatrix}\right)$, the relation $\operatorname{diag}(s,s^{-1})u(c)=u(s^2c)\operatorname{diag}(s,s^{-1})$ and the fact that the action is a right action show that a term $c^j$, $j\ge 1$, in the component of $u(c)\cdot x_\Delta$ along $x_{\Delta'}$ occurs only if $e_\Delta=e_{\Delta'}+2j$. Hence $T$ is triangular for the order of the weights, with $z^{-e_\Delta}$ on the diagonal.

\emph{Count.} More generally, if $T$ is triangular with diagonal entries $z^{-e_j}$ and $H^1=0$, the space of sections has dimension at most $\sum_j(1+e_j)$. Induct on $\dim M$. The line spanned by a vector of least weight $e$ gives an exact sequence $0\to\mathcal O(e)\to\mathcal E\to\mathcal E'\to 0$. Then $H^1(\mathcal E')=0$. The long exact sequence $0\to H^0(\mathcal O(e))\to H^0(\mathcal E)\to H^0(\mathcal E')\to H^1(\mathcal O(e))\to 0$ gives $\dim H^0(\mathcal E)\le\dim H^0(\mathcal E')+\dim H^0(\mathcal O(e))-\dim H^1(\mathcal O(e))=\dim H^0(\mathcal E')+1+e$ (\lean{BundleLib/\allowbreak{}Euler}).
\end{proof}

\subsection{A compatible Frobenius splitting}
For a set $\Sigma\subset\{1,\dots,n\}$ of positions, the \emph{coordinate locus} $Z_\Sigma(w)$ consists of the points of $w$ with $g_k=1$ for all $k\notin\Sigma$. The \emph{big cell} consists of the points $(y(z_1),\dots,y(z_n))$, and a section is determined by its values there, also on each coordinate locus. Let $q=p^e$. The \emph{Cartier operator} on polynomials in the coordinates of the big cell is
\[
\mathcal C\Bigl(\sum_{\mathbf a}c_{\mathbf a}z^{\mathbf a}\Bigr)=\sum_{\mathbf a}c_{q\mathbf a}^{1/q}z^{\mathbf a}.
\]
It satisfies $\mathcal C(g^qf)=g\,\mathcal C(f)$ and commutes with setting any coordinate to zero. The same formula extends it to functions that become polynomial after multiplication by a power of a fixed nonzero polynomial.

Write $H^0(w,\mathbf t;\rho^r)$ for the space of sections of multidegree $\mathbf t$ with the additional factor $\rho(b)^r$ in the last position, and $(b\cdot F)(g_1,\dots)=F(bg_1,\dots)$.

\begin{lemma}\label{lem:cartier}
Let $w$ be nonempty. For every $F\in H^0(w,q\mathbf t;\rho^{q-1})$ there is $\mathcal C(F)\in H^0(w,\mathbf t)$ whose values on the big cell are given by the Cartier operator. Moreover $\mathcal C(b\cdot F)^q=\rho(b)^{q-1}\,(b\cdot\mathcal C(F))^q$ for all $b\in\mathcal B$.
\end{lemma}

\begin{proof}
Induct on $n$. For the empty word $\mathcal C$ is the $q$-th root, and the extra factor $\rho^{q-1}$ is carried by the action on slices. Let $w=(i,w')$ and write $b\cdot G$ for the twisted action on slices from the proof of Lemma~\ref{lem:good}. By induction $\mathcal C(b\cdot G)^q=\rho(b)^{q-1}(b\cdot\mathcal C(G))^q$ on slices. Consider a family of slices of the form $z\mapsto\beta(z)\cdot\sum_j\alpha_j(z)G_j$, where $\beta(z)\in\mathcal B$ depends regularly on $z$ and $\rho(\beta(z))^{q-1}=W(z)$. If $\mathcal C(W\alpha_j)=\kappa^{1/q}\gamma_j$, then applying $\mathcal C$ to the slices and then in the variable $z$ gives $\kappa^{1/q}\,\beta(z)\cdot\sum_j\gamma_j(z)\mathcal C(G_j)$, because the coefficients of $\beta(z)\cdot\mathcal C(G_j)$ enter to the $q$-th power.

\emph{Extension over infinity.} Let $w_0=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ and $\beta_0(z)=\left(\begin{smallmatrix}z&1\\0&z^{-1}\end{smallmatrix}\right)$, so that $y(z)=w_0y(-1/z)\beta_0(z)$ and $W(z)=z^{q-1}$. Write $F_{w_0y(u)}=\sum_jP_j(u)G_j$. For a monomial $(-1/z)^k$ with $k=qk'+r$ and $0\le r<q$, the function $z^{q-1}(-1/z)^k$ is $(-1/z)^{qk'}$ times $\pm z^{q-1-r}$, so its image under $\mathcal C$ is a multiple of $(-1/z)^{k'}$. Hence there is a polynomial family $H(u)$ of sections in $H^0(w',\mathbf t')$ with $\beta_0(z)\cdot H(-1/z)$ equal to the image of $F_{y(z)}$. The two families glue to an equivariant polynomial family on $\SL_2$, which comes from a section by the proof of Lemma~\ref{lem:good}.

\emph{Equivariance.} The elements $b$ with the stated property form a subgroup, so we check generators. In each case $b\,y(z)=y(\tau(z))\beta(z)$ for generic $z$. If $b$ lies in the unipotent radical, then $\tau(z)=z$, $\beta(z)=y(z)^{-1}by(z)$, and $W(z)=1$, since a nowhere vanishing polynomial in $z$ is constant. If $b$ is diagonal, then $\tau(z)=cz$ and $\beta(z)=b$, and $\mathcal C$ commutes with rescaling. If $b=\left(\begin{smallmatrix}s&c\\0&s^{-1}\end{smallmatrix}\right)$, put $\eta(z)=s+cz$; then $\tau(z)=s^{-1}z/\eta(z)$ and $\beta(z)=\left(\begin{smallmatrix}\eta(z)&c\\0&\eta(z)^{-1}\end{smallmatrix}\right)$. For $k=qk'+r$ we have $\eta(z)^{q-1}\tau(z)^k=\tau(z)^{qk'}(s^{-1}z)^r\eta(z)^{q-1-r}$. The second factor has degree less than $q$, so $\mathcal C$ keeps only its constant term, which is $s^{q-1}=\rho(b)^{q-1}$ if $r=0$ and zero otherwise. The verifications are in \lean{SplitLib/\allowbreak{}CartierMobius}, \lean{SplitLib/\allowbreak{}Step} and \lean{SplitLib/\allowbreak{}StepOut}.
\end{proof}

\begin{proposition}\label{prop:split}
For every nonempty word $w$, every multidegree $\mathbf t$ and every $q=p^e$ there is a map $\varphi\colon H^0(w,q\mathbf t)\to H^0(w,\mathbf t)$ with the following properties for every coordinate locus $Z_\Sigma(w)$. If $x$ vanishes on $Z_\Sigma(w)$, so does $\varphi(x)$. If $y\in H^0(w,\mathbf t)$ and $x=y^q$ on $Z_\Sigma(w)$, then $\varphi(x)=y$ on $Z_\Sigma(w)$.
\end{proposition}

\begin{proof}
For $0\le c<d$ let $v_c$ be the basis vector of $\mathcal F$ spanning $\det E_c$, and put $\theta(\mathbf g)=\prod_c v_c^*(g_1\cdots g_nv_c)$. Then $\theta\in H^0(w,\mathbf 0;\rho)$ and $\theta$ takes the value $1$ at the origin. Put $\varphi(x)=\mathcal C(\theta^{q-1}x)$. By Lemma~\ref{lem:cartier}, $\mathcal C(\theta^{q-1})$ is a section of multidegree zero, hence constant, and its value at the origin is $1$. The first property holds because $\mathcal C$ commutes with restriction to coordinate loci in the big cell. For the second, $\theta^{q-1}(x-y^q)$ vanishes on $Z_\Sigma(w)$, so there $\varphi(x)=y\,\mathcal C(\theta^{q-1})=y$.
\end{proof}

This construction follows the method of Frobenius splitting of Mehta and Ramanathan~\cite{MR}, which we cite through~\cite[Introduction]{Ma} and~\cite[\S3]{CFL}; see also~\cite[\S9]{CFL}.

\section{Generation in degree one}\label{sec:deg}

For Schubert varieties in flag varieties, the ideal of a Schubert subvariety in the homogeneous coordinate ring of a larger one is generated in degree one~\cite[Theorem~8.7(vi)]{CFL}. This is a consequence of standard monomial theory; for Littelmann's bases see~\cite[Theorems~4, 6 and~7]{Li} and for the comparison see~\cite[\S8.3, \S9]{CFL}. We prove the following substitute on Bott--Samelson varieties. A \emph{subword} of $w$ is obtained by deleting some letters of $w$.

\begin{theorem}\label{thm:gen}
Let $K$ be algebraically closed of characteristic $p>0$, let $d\ge 2$, and let $v$ be a subword of the cyclic word $w_n$. If a homogeneous polynomial $f$ of degree $m+1$ in the \Pl{} coordinates vanishes on $v$, then there are linear forms $\ell_1,\dots,\ell_k$ vanishing on $v$ and forms $h_1,\dots,h_k$ of degree $m$ such that $f-\sum_j\ell_jh_j$ vanishes on $w_n$.
\end{theorem}

\subsection{Quotient maps}
A \emph{quotient map} for a subspace $L\subset E_{-M}$ is a linear map $\pi$ from $E_{-M}$ onto $K^M$ with kernel $L$. For a set $H$ of $M$ integers $y\ge -M$ let $\Delta_H$ be the symmetric difference of $H$ and $\{-M,\dots,-1\}$, so that $S(\Delta_H)=\{y\ge -M\}\setminus H$. We call the elements of $H$ the \emph{holes}.

\begin{lemma}\label{lem:dict}
Let $\mathbf g$ be a point of a word of length $n$, compute coordinates with $R\ge\max(n+2,2M)$, and let $\pi$ be a quotient map for the endpoint $L\subset E_{-M}$. There is $\kappa\in K^\times$ such that $x_{\Delta_H}(\mathbf g)=\kappa\,\varepsilon_H\det(\pi(e_y))_{y\in H}$ for every set $H$ of $M$ holes in $[-M,R/2)$, where $\varepsilon_H=\pm1$ depends only on $H$. Every other \Pl{} coordinate of $\mathbf g$ vanishes.
\end{lemma}

\begin{proof}
Restrict to the window $[-M,R)$; the bound on $R$ ensures $E_R\subset L$. This is the standard duality between the \Pl{} coordinates of a subspace and those of the quotient map: the minor of a basis matrix of $L/E_R$ on a set of rows is, up to a fixed scalar and the sign of the shuffle, the minor of $\pi$ on the complementary columns. Coordinates involving an index below $-M$ vanish because $L\subset E_{-M}$, and those with an index at least $R/2$ vanish by convention. The bookkeeping for windows is in \lean{LatLib/\allowbreak{}Win} and \lean{LatLib/\allowbreak{}Dict}.
\end{proof}

\subsection{A basis on cyclic words}
For $n\ge 1$ put $M=\lceil n/(d-1)\rceil$ and $r=n+1-(d-1)(M-1)$, so that $2\le r\le d$. An \emph{admissible tuple} is a sequence of integers $\mathbf o=(o_0,\dots,o_{M-1})$ with $0\le o_0<r$ and $0\le o_{k+1}-o_k<d$. There are $rd^{M-1}$ of them. The associated holes are
\[
y_k=n-1-d(M-1-k)-o_k,\qquad 0\le k<M.
\]
They increase strictly and lie in $[-M,n)$. Let $x_{\mathbf o}$ be the \Pl{} coordinate with these holes.

For a linear form $\psi$ on $K((t))^d$ and an integer $l$, let $L(l,\psi)=\{x\in E_l:\psi(t^jx)=0\text{ for all }j\ge 0\}$.

\begin{lemma}\label{lem:cyc}
Let $M=\lceil n/(d-1)\rceil$. If $\psi$ vanishes on $E_n$ but not on $E_{(d-1)M-d}$, then $w_n$ reaches $L(-M,\psi)$.
\end{lemma}

\begin{proof}
Induct on $n$; for $n=0$ we have $M=0$ and $L(0,\psi)=E_0$. For the step from $n$ to $n+1$, choose $g$ in the copy of $\SL_2$ for the letter $n$ such that $\psi'=\psi\circ g$ vanishes at $e_n$, hence on $E_n$. If $g$ preserves $E_l$, then $gL(l,\psi')=L(l,\psi)$. If $M$ does not change, then $-M\not\equiv n$ and $g$ preserves both $E_{-M}$ and $E_{(d-1)M-d}$, so the induction hypothesis applies. Otherwise $n=(d-1)M$ and $(d-1)(M+1)-d=n-1$. Then $\psi'(e_{n-1})\ne 0$, and for $x\in E_{-M-1}$ the condition $\psi'(t^Mx)=0$ says that the coordinate of $x$ at $-M-1$ vanishes. Thus $L(-M-1,\psi')=L(-M,\psi')$, and $g$ preserves $E_{-M-1}$.
\end{proof}

\begin{proposition}\label{prop:span}
For $n\ge 1$ the coordinates $x_{\mathbf o}$, as $\mathbf o$ runs over the admissible tuples, form a basis of $H^0(w_n)$. In particular $\dim H^0(w_n)=rd^{M-1}$.
\end{proposition}

For $n=(d-1)M$ this dimension is $d^M$, in agreement with the tensor product formula for affine Demazure modules. We know that formula, due in type $A$ to Shimozono and to Magyar, through~\cite[Theorem~5.1.2]{KLMW}; Fourier and Littelmann generalized it~\cite[Theorem~1]{FL}. We do not use it.

\begin{proof}
\emph{Independence.} Let $\psi$ vanish on $E_n$, put $\gamma_s=\psi(e_{n-1-s})$ for $s\ge 0$ and $\gamma_s=0$ for $s<0$, and assume $\gamma_0\ne 0$. By Lemma~\ref{lem:cyc} the word $w_n$ reaches $L(-M,\psi)$, which has the quotient map $\pi(x)=(\psi(t^{M-1-k}x))_{0\le k<M}$. The minor of $\pi$ on the holes of $\mathbf o$ is
\[
P_{\mathbf o}=\det\bigl(\gamma_{o_j+d(k-j)}\bigr)_{0\le k,j<M}.
\]
Give $\gamma_s$ the weight $s^2$. The term of $P_{\mathbf o}$ for a permutation $\sigma$ has weight $\sum_j(b_{\sigma(j)}-c_j)^2$, where $b_k=dk$ and $c_j=dj-o_j$ are both strictly increasing. By the rearrangement inequality the diagonal term $\prod_j\gamma_{o_j}$ is the unique term of least weight. Distinct admissible tuples give distinct diagonal monomials, so the $P_{\mathbf o}$ are linearly independent, also as functions on $\{\gamma_0\ne 0\}$. By Lemma~\ref{lem:dict} the $x_{\mathbf o}$ are independent on $w_n$.

\emph{Upper bound.} We show $\dim H^0(w_n)\le rd^{M-1}$ by induction on $n$. For $n=1$ this is the first part of Lemma~\ref{lem:bound}. Assume the result for $n$. Since $w_{n+1}=(n,w_n)$, Lemma~\ref{lem:bound} gives $\dim H^0(w_{n+1})\le\sum_{\mathbf o}(1+e_{\mathbf o})$ with $e_{\mathbf o}=\pr{\Delta_H}{\alpha_n^\vee}$ for the holes $H$ of $\mathbf o$. Unwinding the definition,
\[
e_{\mathbf o}=[n\equiv -M]+\sum_k\varepsilon(o_k),\qquad \varepsilon(o)=[o\equiv 0]-[o\equiv -1],
\]
with congruences modulo $d$. Given $o_k$, the next entry runs through a full set of residues, over which $\varepsilon$ sums to zero. Since $n+M\equiv r$, the first term is $[r=d]$. If $r<d$, then $\sum_{o_0<r}\varepsilon(o_0)=1$ and the bound is $(r+1)d^{M-1}$. If $r=d$, the bound is $2d^M$. In both cases this is the number of admissible tuples for $n+1$.
\end{proof}

\subsection{Lifting to a tower}
Fix $n\ge 1$ and $w=w_n$, and let $v$ be the subword selected by a set $\Sigma$ of positions. A \emph{tower} with $m$ tails is a word $T_m=(w,u_1,\dots,u_m)$ in which each $u_j$ is a nonempty cyclic word containing the reverse of $T_{j-1}$ followed by $w$ as a subword. Such tails exist because every word is a subword of a sufficiently long cyclic word. Let $\mathbf 1_m$ be the multidegree on $T_m$ with entry $1$ at the end of $w$ and of each tail and $0$ elsewhere. We write points of $T_m$ as $(\mathbf g,\mathbf g')$ and identify $\mathbf g$ with the point $(\mathbf g,\mathbf 1)$ in which all entries of the tails are trivial; there all $m+1$ endpoints coincide.

\begin{lemma}\label{lem:lift}
Let $f$ be a form of degree $m+1$ vanishing on $v$. There is $x\in H^0(T_m,\mathbf 1_m)$ such that $x(\mathbf g,\mathbf g')=0$ whenever $\mathbf g\in Z_\Sigma(w)$, and $x(\mathbf g,\mathbf 1)=f(\mathbf g)$ for all $\mathbf g$.
\end{lemma}

\begin{proof}
Suppose given nonnegative integers $a,c$ and a form $h$ of degree $a+cm$. In each monomial of $h$, evaluate $a$ of the factors at the endpoint of $w$ and $c$ at the endpoint of each tail. This gives a section on $T_m$ of multidegree $a$ at the end of $w$ and $c$ at the end of each tail, which agrees with $h$ on the points $(\mathbf g,\mathbf 1)$. Let $q=p^{m+1}\ge m+1$. Apply this to $h=f$ with $a=c=1$ to get $y\in H^0(T_m,\mathbf 1_m)$, and to $h=f^{q-1}$ with $a=q-m-1$ and $c=q$ to get $F$. Let $f_0$ be $f$ evaluated at the endpoint of $w$. Then $f_0F\in H^0(T_m,q\mathbf 1_m)$ vanishes wherever $\mathbf g\in Z_\Sigma(w)$ and equals $y^q$ on the locus of points $(\mathbf g,\mathbf 1)$. Both loci are coordinate loci, and $x=\varphi(f_0F)$ from Proposition~\ref{prop:split} has the required properties.
\end{proof}

\subsection{Peeling}

\begin{lemma}\label{lem:peelbs}
Let $T$ and $w$ be nonempty words and $u$ a word containing the reverse of $T$ followed by $w$ as a selected subword. For points $\boldsymbol\pi=(\pi_1,\dots,\pi_l)$ of $T$ and $\mathbf z$ of $w$, let $\langle\boldsymbol\pi,\mathbf z\rangle$ be the point of $(T,u)$ that begins with $\boldsymbol\pi$ and continues in the selected positions of $u$ with $(\pi_l^{-1},\dots,\pi_1^{-1},\mathbf z)$. Let $x$ be a section on $(T,u)$ of multidegree $\mathbf t$ on $T$ and $1$ at the end of $u$. Then $\boldsymbol\pi\mapsto x\langle\boldsymbol\pi,\mathbf z\rangle$ lies in $H^0(T,\mathbf t)$ and $\mathbf z\mapsto x\langle\boldsymbol\pi,\mathbf z\rangle$ lies in $H^0(w)$.
\end{lemma}

\begin{proof}
The second claim follows by fixing the initial entries and restricting to a subword. For the first, replace $(\pi_k,\pi_{k+1})$ by $(\pi_kb,b^{-1}\pi_{k+1})$. On the return path the pair $(\pi_{k+1}^{-1},\pi_k^{-1})$ becomes $(\pi_{k+1}^{-1}b,b^{-1}\pi_k^{-1})$. Since the return path carries no multiplicity, the value is multiplied by $\chi(b)^{t_k}$. If $k=l$, the element $b$ at the end of $\boldsymbol\pi$ cancels against $b^{-1}$ at the start of the return path. The formal verification is in \lean{AlgLib/\allowbreak{}Peeling}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gen}]
If $n=0$, then $f$ vanishes on $w_0$. Let $n\ge 1$ and take $x$ as in Lemma~\ref{lem:lift}. We show by induction on $m$ that for every $x\in H^0(T_m,\mathbf 1_m)$ vanishing over $Z_\Sigma(w)$, the function $\mathbf g\mapsto x(\mathbf g,\mathbf 1)$ is a sum $\sum_j\ell_jh_j$ as in the theorem. For $m=0$ this is Proposition~\ref{prop:span}.

Let $m\ge 1$ and put $G(\mathbf g,\mathbf z)=x\langle(\mathbf g,\mathbf 1),\mathbf z\rangle$, peeling off the last tail. For fixed $\mathbf z$, Lemma~\ref{lem:peelbs} and the induction hypothesis show that $G(\cdot,\mathbf z)$ is generated in degree one. For fixed $\mathbf g$, $G(\mathbf g,\cdot)$ lies in the finite dimensional space $H^0(w)$, so by Proposition~\ref{prop:span} it is given by a linear form. Expanding in a basis of $H^0(w)$, we get $G(\mathbf g,\mathbf z)=\sum_iG_i(\mathbf g)c_i(\mathbf z)$ with each $c_i$ a linear form and each $G_i$ a combination of functions $G(\cdot,\mathbf z)$. Hence the diagonal $G(\mathbf g,\mathbf g)$ has the required shape. Finally, the slice of $x$ over $(\mathbf g,\mathbf 1)$ is a section on $Z(u_m)$, hence a combination of \Pl{} coordinates by Proposition~\ref{prop:span}. The path that returns along the reverse of $\mathbf g$ and then follows $\mathbf g$ again has the same coordinates as the trivial path, so $G(\mathbf g,\mathbf g)=x(\mathbf g,\mathbf 1)$.
\end{proof}

\section{From Bott--Samelson varieties to matrices}\label{sec:bridge}

The strategy of this section goes back to Magyar~\cite[\S2.1]{Mg} and to Kreiman, Lakshmibai, Magyar and Weyman~\cite[\S5.2 and Proposition~5.2.4]{KLMW}, who build on Lusztig's identification of nilpotent orbit closures with open subsets of affine Schubert varieties~\cite{Lu}, known to us through~\cite[Theorem~5.2.2]{KLMW}. Until Section~\ref{sec:cone} the field $K$ is algebraically closed, $N\ge 2$, and we take $d=N$.

\subsection{Frames and lattices}
Let $\Psi$ be the $N\times N$ matrix with columns $\psi_0,\dots,\psi_{N-1}$. For a \emph{frame} $(A,\Psi)$ with $A^N=0$, let $\pi_{A,\Psi}\colon E_{-N}\to K^N$ be the map sending $t^ae_{-N+i}=e_{-N+i+Na}$ to $A^a\psi_i$, and let $L(A,\Psi)$ be its kernel. Then $\pi_{A,\Psi}\circ t=A\circ\pi_{A,\Psi}$, and the minor of $\pi_{A,\Psi}$ on the indices $-N+i_k+Na_k$ is the value of the \Pl{} function $[\mathbf y]$ at $(A,\Psi)$. If $\Psi$ is invertible, $\pi_{A,\Psi}$ is a quotient map for $L(A,\Psi)$. Conversely, every $t$-stable subspace $L$ with $t^NE_{-N}\subset L\subset E_{-N}$ and $\dim E_{-N}/L=N$ arises in this way: identify $E_{-N}/L$ with $K^N$, let $A$ be the action of $t$, and let $\psi_i$ be the image of $e_{-N+i}$ (\lean{LatLib/\allowbreak{}Quot}).

\subsection{A word for the orbit}
For $c\ge 0$ and $0\le m\le d$ define the \emph{block word} recursively by $\beta(c,0)=()$ and $\beta(c,m+1)=(\beta(c+1,m),c+1,\dots,c+m)$, with letters read modulo $d$. Its letters preserve $E_c$ and $E_{c+m}$.

\begin{lemma}\label{lem:block}
For every subspace $U$ with $E_{c+m}\subset U\subset E_c$ there are $a\le m$ and a point of $\beta(c,m)$ carrying $E_{c+a}$ to $U$.
\end{lemma}

\begin{proof}
Induct on $m$; the case $m=0$ is trivial. For the step from $m$ to $m+1$, let $g$, coming from $\beta(c+1,m)$, carry $E_{c+1+a}$ to $U\cap E_{c+1}$. If $U\subset E_{c+1}$ we are done. Otherwise $U=(U\cap E_{c+1})+Ku$ with $u_c\ne 0$. It suffices to carry $E_{c+a}$ to $E_{c+a+1}+Kw$, where $w=g^{-1}u$, by the word $(c+1,\dots,c+m)$. This is done by induction on $a$. If $a=0$, the target is $E_c$. If $a\ge 1$, choose $h$ for the letter $c+1$ such that $hw\in E_{c+1}$ has nonzero coordinate at $c+1$. By induction the word $(c+2,\dots,c+m)$ carries $E_{c+a}$ to $E_{c+a+1}+Khw$, and $h^{-1}$, which preserves $E_{c+a+1}$, carries this to the target.
\end{proof}

Let $r_j=\sum_l\max(\mu_l-j,0)$ be the rank of $A_0^j$ for $A_0\in\orb_\mu$, let $c_j=r_j-r_{j+1}$ be the length of column $j$ of $\mu$, and put $s_j=c_0+\dots+c_{j-1}$. Let $w_\mu$ be the concatenation of the words $\beta(s_j,N)$ for $j=0,\dots,N-1$.

\begin{lemma}\label{lem:word}
\begin{enumerate}
\item The endpoint of every point of $w_\mu$ has a quotient map $\pi_{A,\Psi}$ with $A^N=0$ and $\rk A^j\le r_j$ for all $j$.
\item For $A\in\orb_\mu$ and $\Psi$ invertible, $w_\mu$ reaches $L(A,\Psi)$.
\item For $A\in\orb_{(N)}$ and $\Psi$ invertible, the cyclic word $w_{(N-1)N}$ reaches $L(A,\Psi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We work with the shifted spaces $tL\subset E_0$, noting that $t\,gE_0=gE_N$.

(1) Let $g_j$ be the product along the first $j$ blocks and $M_j=g_jE_{s_j}$. Since block $j$ preserves $E_{s_j}$ and $tE_{s_j}$, we have $tM_j\subset M_{j+1}\subset M_j$ with $\dim M_j/M_{j+1}=c_j$. Thus $t^jE_0\subset M_j$ and $\dim M_j/M_N=r_j$. Since $s_N=N$, we have $M_N=tL$ for the endpoint $L$, and $t^NE_0\subset M_N\subset E_0$. We get a quotient map $\pi_{A,\Psi}$ for $L$, and $\rk A^j=\dim(t^jE_0+M_N)/M_N\le r_j$.

(2) Put $M_j=t^jE_0+tL(A,\Psi)$. Then $tM_j\subset M_{j+1}\subset M_j$, $\dim M_j/M_{j+1}=c_j$ and $M_N=tL(A,\Psi)$. If $g_jE_{s_j}=M_j$, Lemma~\ref{lem:block} applied to $g_j^{-1}M_{j+1}$, with $a=c_j$ by comparing codimensions, extends $g_j$ to $g_{j+1}$ with $g_{j+1}E_{s_{j+1}}=M_{j+1}$.

(3) Choose a linear form $\xi$ on $K^N$ that does not vanish on the image of $A^{N-1}$. Then $v=0$ whenever $\xi(A^jv)=0$ for all $j$, so $L(A,\Psi)=L(-N,\xi\circ\pi_{A,\Psi})$. The form $\xi\circ\pi_{A,\Psi}$ vanishes on $E_{(N-1)N}$ but not on $E_{(N-2)N}$, so Lemma~\ref{lem:cyc} applies with $M=N$.
\end{proof}

\subsection{Homogenization}

\begin{proposition}\label{prop:core}
Let $K$ be algebraically closed of positive characteristic and $N\ge 2$. Let $\mathcal R_\mu\subset K[X]$ be the set of restrictions to $\Psi=1$ of linear combinations of \Pl{} functions vanishing at all $(A,\Psi)$ with $A\in\orb_\mu$. Then $I(\orb_\mu)\subset(\mathcal R_\mu)+I(\orb_{(N)})$.
\end{proposition}

\begin{proof}
Choose $n\ge\max(N\abs{w_\mu},(N-1)N)$. Then $w_\mu$ and $w_{(N-1)N}$ are subwords of $w_n$, since every block of $N$ consecutive letters of $w_n$ contains every letter. Let $\sigma$ be the homomorphism from polynomials in the \Pl{} coordinates to $K[X,\psi]$ sending $x_{\Delta_H}$ to $\varepsilon_H[\mathbf y_H]$, where $\mathbf y_H$ lists the pairs corresponding to the holes $H$, and all other coordinates to zero. Here the holes run over $[-N,R/2)$ for $R=4(n+1)$. By Lemma~\ref{lem:dict}, a homogeneous polynomial $F$ vanishes at a point whose endpoint has quotient map $\pi_{A,\Psi}$ if and only if $\sigma(F)$ vanishes at $(A,\Psi)$.

Let $f\in I(\orb_\mu)$ be nonzero and $e=\deg f+1$. The functions $y_0=\det\Psi$ and $y_{ab}=(\adj(\Psi)A\Psi)_{ab}$ are \Pl{} functions: the second is obtained from the first by replacing the column $\psi_a$ with $A\psi_b$. Choose linear forms in the \Pl{} coordinates that $\sigma$ sends to these functions, and let $F$ be the homogenization of $f$ to degree $e$ in which $y_{ab}$ replaces $x_{ab}$ and $y_0$ is the extra variable. At a frame $(A,\Psi)$ with $A^N=0$, the value of $\sigma(F)$ is $(\det\Psi)^ef(\Psi^{-1}A\Psi)$ if $\Psi$ is invertible and $0$ otherwise. By Lemma~\ref{lem:word}(1) and the description of $\Ob_\mu$ in the proof of Lemma~\ref{lem:points}, $F$ vanishes on $w_\mu$.

Theorem~\ref{thm:gen} gives linear forms $\ell_j$ vanishing on $w_\mu$ and forms $h_j$ such that $F-\sum_j\ell_jh_j$ vanishes on $w_n$. By Lemma~\ref{lem:word}(2), $\sigma(\ell_j)$ vanishes at all $(A,\Psi)$ with $A\in\orb_\mu$ and $\Psi$ invertible, hence at all $(A,\Psi)$ with $A\in\orb_\mu$. So its restriction to $\Psi=1$ lies in $\mathcal R_\mu$. By Lemma~\ref{lem:word}(3), $f$ minus the restriction of $\sigma(\sum_j\ell_jh_j)$ to $\Psi=1$ vanishes on $\orb_{(N)}$.
\end{proof}

\subsection{The nilpotent cone}\label{sec:cone}
The radicality of the ideal of the nilpotent cone is a classical theorem of Kostant~\cite{Ko}, which we know through his announcement~\cite[p.~521]{KoA} and through~\cite[pp.~3 and~21]{PR}. In every characteristic it also follows from~\cite[Theorem~3.8]{MWY2} and~\cite[Theorem~1.1]{JPS}. The antidiagonal leading terms used below also appear in~\cite[proof of Theorem~1.1, after~(1.2.2)]{JPS}.

\begin{lemma}\label{lem:cone}
Over every field the ideal $J_{(N)}$ is radical. If $K$ is algebraically closed, then $I(\orb_{(N)})\subset J_\mu$.
\end{lemma}

\begin{proof}
For $\mu=(N)$ only the minors of size $N$ contribute. Thus $J_{(N)}$ is generated by the sums $g_c$ of the principal minors of $X$ of size $c+1$, for $0\le c<N$, which up to sign are the coefficients of $\det(z-X)$ and lie in every $J_\mu$. Index rows and columns from $0$ and give $x_{ij}$ the weight $4N^2+1-(i+j)^2$. Consider a term $\prod_{a\in S}x_{\tau(a)a}$ of $g_c$ and put $u_a=\tau(a)+a$. Since $\sum_au_a=2\sum_{a\in S}a\ge c(c+1)$,
\[
\sum_au_a^2-(c+1)c^2=\sum_a(u_a-c)^2+2c\Bigl(\sum_au_a-c(c+1)\Bigr)\ge 0,
\]
with equality only for the antidiagonal monomial $\prod_{i+j=c}x_{ij}$. These leading monomials are squarefree and pairwise coprime. By Buchberger's product criterion the $g_c$ form a Gr\"obner basis for any monomial order refining the weight. If a nonzero $h$ is reduced modulo this basis, then $h^k\notin J_{(N)}$, because a squarefree monomial dividing the leading monomial of $h^k$ divides that of $h$. The second claim follows from Lemma~\ref{lem:points}.
\end{proof}

\subsection{Radicality in every characteristic}

\begin{theorem}\label{thm:rad}
Over every field $K$ the ideal $J_\mu$ is radical.
\end{theorem}

\begin{proof}
First let $K$ be algebraically closed of positive characteristic. By Lemma~\ref{lem:points} it suffices to show $I(\orb_\mu)\subset J_\mu$. If $N=1$, then $\mu=(1)$ and Lemma~\ref{lem:cone} applies. Otherwise combine Proposition~\ref{prop:core}, Lemma~\ref{lem:cone} and Proposition~\ref{prop:lin}, which gives $\mathcal R_\mu\subset J_\mu$.

Next let $K=\Q$. The generators of $J_\mu$ are homogeneous polynomials with integer coefficients, so every element of $J_\mu$ of degree at most $e$, over any field, is a linear combination of products of a generator with a monomial of degree at most $e$. It suffices to treat squares. Suppose $f$ has integer coefficients, $f^2\in J_\mu$ over $\Q$ and $f\notin J_\mu$. Then $bf^2$ lies in the ideal generated over $\Z$ for some integer $b\ne 0$. Choose a linear functional $\Lambda$ with integer coefficients that vanishes on all such products for $e=\deg f$ and satisfies $\Lambda(f)\ne 0$. Over the algebraic closure of $\mathbb F_p$ for a prime $p$ not dividing $b\,\Lambda(f)$, we get $f\in J_\mu$, contradicting $\Lambda(f)\ne 0$.

If $K$ has characteristic zero, then $K[X]/J_\mu=K\otimes_\Q(\Q[X]/J_\mu)$ is reduced because $\Q$ is perfect. Finally, for any field $K$ of positive characteristic with algebraic closure $\overline K$, applying a $K$-linear retraction $\overline K\to K$ to coefficients shows that $J_\mu$ over $K$ is the contraction of $J_\mu$ over $\overline K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weyman}]
Combine Proposition~\ref{prop:gen}, Lemma~\ref{lem:points} and Theorem~\ref{thm:rad}.
\end{proof}

\section{\FMK{} schemes}\label{sec:fm}

In this section $K$ is algebraically closed, $d\ge 2$, $G=\GL_d$ or $\SL_d$, and $\lambda=(\lambda_1\ge\dots\ge\lambda_d)\in\Z^d$ is a dominant coweight of $G$, so that $\abs\lambda:=\sum_i\lambda_i=0$ if $G=\SL_d$. We write $R$ for an arbitrary commutative $K$-algebra.

\subsection{Definitions}
Weights of $G$ are tuples $\eta\in\Z^d$, dominant if nonincreasing; for $\SL_d$ they represent classes modulo $(1,\dots,1)$. Put $\pr{\lambda}{\eta}=\sum_i\lambda_i\eta_i$ and $w_0\eta=(\eta_d,\dots,\eta_1)$. Let $B\subset G$ be the Borel subgroup of lower triangular matrices, on which a weight $\eta$ defines the character $b\mapsto\prod_ib_{ii}^{\eta_i}$. The induced module $\Ind_B^G(\eta)$ consists of the regular functions $f$ on $G$ with $f(gb)=\eta(b)^{-1}f(g)$ for $b\in B$. The \emph{Weyl module} is $V(\eta)=\Ind_B^G(-w_0\eta)^*$. We follow~\cite[\S4.2.5]{KPZ}, through which we cite the standard reference~\cite[II.2]{Ja}. The group $G$ acts on induced modules by $(hf)(x)=f(h^{-1}x)$ and on $V(\eta)$ by the contragredient action.

\begin{definition}\label{def:gr}
A \emph{lattice} over $R$ is a finitely generated projective $R[[t]]$-submodule $L\subset R((t))^d$ spanning $R((t))^d$. Let $\Lambda_0=R[[t]]^d$. The set $\Gr_G(R)$ consists of all lattices if $G=\GL_d$, and of those with $\bigwedge^dL=R[[t]]$ inside $R((t))$ if $G=\SL_d$. A \emph{frame} of $L$ is an element $g\in G(R((t)))$ with $L=g\Lambda_0$.
\end{definition}

This is the lattice description of the affine Grassmannian~\cite[Definitions~1.1.1 and~1.1.2]{Zh}; for $\SL_d$ see~\cite[(6.8)]{PR} and~\cite[Lemma~3.2]{BHY2}. The sources~\cite{KMW,KPZ,BHY2} describe points as bundles with a trivialization.

\begin{definition}\label{def:fm}
For a frame $g$ and a dominant weight $\eta$, put $L^0_\eta=V(\eta)\otimes_K R[[t]]$ and $L_\eta=gL^0_\eta$ inside $V(\eta)\otimes_KR((t))$. We say that $g$ \emph{satisfies the \FMK{} bounds} if for every dominant weight $\eta$
\begin{equation}\label{eq:fm}
t^{-\pr{\lambda}{w_0\eta}}L_\eta\subset L^0_\eta\subset t^{-\pr{\lambda}{\eta}}L_\eta.
\end{equation}
The \emph{\FMK{} scheme} $\FM_\lambda$ has as $R$-points the lattices $L\in\Gr_G(R)$ such that, for every homomorphism $R\to S$ of $K$-algebras, every frame of the base change $L_S$ satisfies these bounds.
\end{definition}

The bounds~\eqref{eq:fm} are those of~\cite[Definition~4.2.6 and~(4.2.7)]{KPZ} and~\cite[(24)]{BHY2}. Imposing them in every frame after every base change follows the local test in the proof of~\cite[Proposition~2.1.4]{Zh}; Lemma~\ref{lem:closed} shows that this is a condition on $L$ alone.

\begin{definition}\label{def:sch}
Let $t^\lambda=\operatorname{diag}(t^{\lambda_1},\dots,t^{\lambda_d})$. A family of subsets $Z(R)$ of lattices is a \emph{closed subfunctor} of $\Gr_G$ if for every $L\in\Gr_G(R)$ there is an ideal $I\subset R$ such that $L_S\in Z(S)$ exactly when $R\to S$ kills $I$. The \emph{Schubert variety} $\Gr_{\le\lambda}$ has as $R$-points the lattices $L\in\Gr_G(R)$ that lie in every closed subfunctor containing all points of the orbit $G(K[[t]])\,t^\lambda\Lambda_0$.
\end{definition}

This expresses the reduced closure of the orbit~\cite[\S4.1.1]{KPZ},~\cite[\S2.3]{KMW} in terms of points.

\subsection{Weyl modules}
We give direct arguments for the standard facts on induced modules that we need.

\begin{lemma}\label{lem:weyl}
Let $\eta$ be a dominant weight and $f\in\Ind_B^G(-w_0\eta)$. For every $x\in G(K)$, all exponents of $s$ in the Laurent polynomial $s\mapsto f(s^\lambda x)$ are at least $\pr{\lambda}{w_0\eta}$, and all exponents in $s\mapsto f(s^{-\lambda}x)$ are at least $-\pr{\lambda}{\eta}$. Moreover $\Ind_B^G(-w_0\eta)$ is finite dimensional.
\end{lemma}

\begin{proof}
Here $s^\lambda=\operatorname{diag}(s^{\lambda_1},\dots,s^{\lambda_d})$. More generally let $f\in\Ind_B^G(\nu)$ and let $\kappa$ be a dominant coweight of $G$. Let $U^+$ be the group of upper unitriangular matrices. Every matrix whose trailing principal minors are nonzero lies in $U^+B$, so a regular function on $G$ is determined on $U^+B$. For $u\in U^+$ and $b\in B$,
\[
f(s^\kappa ub)=\nu(b)^{-1}s^{-\pr{\kappa}{\nu}}f(s^\kappa us^{-\kappa}).
\]
Conjugation by $s^\kappa$ multiplies the entry $u_{ij}$, $i<j$, by $s^{\kappa_i-\kappa_j}$ with $\kappa_i\ge\kappa_j$. Hence all exponents are at least $-\pr{\kappa}{\nu}$, and this persists for all $x\in G(K)$. Taking $\nu=-w_0\eta$ and $\kappa=\lambda$ gives the first bound. For the second, let $\dot w_0\in G(K)$ be a monomial matrix reversing the coordinates. Then $s^{-\lambda}=\dot w_0^{-1}s^{-w_0\lambda}\dot w_0$, and $-w_0\lambda$ is dominant, so the exponents are at least $\pr{w_0\lambda}{\nu}=\pr{\lambda}{w_0\nu}$.

For finiteness take the strictly dominant coweight $\kappa=(d-1,d-3,\dots,1-d)$. Each entry of $U^+$ then has positive weight $\kappa_i-\kappa_j$, and the two bounds show that the restriction of $f$ to $U^+$ is a polynomial of bounded degree. This restriction determines $f$.
\end{proof}

\begin{proposition}\label{prop:coeff}
Let $g\in G(R((t)))$.
\begin{enumerate}
\item $g$ satisfies the \FMK{} bounds if and only if for every dominant $\eta$, every $f\in\Ind_B^G(-w_0\eta)$ and every $x\in G(K)$,
\begin{equation}\label{eq:coeff}
f(gx)\in t^{\pr{\lambda}{w_0\eta}}R[[t]],\qquad f(g^{-1}x)\in t^{-\pr{\lambda}{\eta}}R[[t]].
\end{equation}
\item If $g$ satisfies~\eqref{eq:coeff}, so does $gh$ for every $h\in G(R[[t]])$. Every $ht^\lambda$ with $h\in G(K[[t]])$ satisfies~\eqref{eq:coeff}.
\item If $g$ satisfies~\eqref{eq:coeff}, then $g$ \emph{satisfies the minor bounds}: for $1\le j\le d$ every $j\times j$ minor of $g$ lies in $t^{\lambda_{d-j+1}+\dots+\lambda_d}R[[t]]$, and $\det g$ generates $t^{\abs\lambda}R[[t]]$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Choose points $y_k\in G(K)$ and functions $f_k$ in the induced module with $f=\sum_kf(y_k)f_k$ for all $f$. Then $f(gz)=\sum_kf(gy_k)f_k(z)$ for $z$ over any $K$-algebra, since the identity holds on $G(K)$. The evaluations at points of $G(K)$ span $V(\eta)$, and $(gv)(f)=v(f(g\,\cdot\,))$. Thus an element $w$ of $V(\eta)\otimes R((t))$ lies in $L^0_\eta$ exactly when $w(f)\in R[[t]]$ for all $f$, and the left inclusion in~\eqref{eq:fm} is the first condition in~\eqref{eq:coeff}. The right inclusion says $g^{-1}L^0_\eta\subset t^{-\pr{\lambda}{\eta}}L^0_\eta$, which is the second condition.

(2) Expand \[f(ghx)=\sum_kf(gy_k)f_k(hx)\qquad\text{and}\qquad f(h^{-1}g^{-1}x)=\sum_kf(h^{-1}y_k)f_k(g^{-1}x).\] Values at integral points are integral. For $t^\lambda$ apply Lemma~\ref{lem:weyl}, and pass to $ht^\lambda$ by the same expansions.

(3) Let $\omega_j=(1^j,0^{d-j})$. Every minor on the last $j$ columns lies in $\Ind_B^G(-w_0\omega_j)$, because $B$ is lower triangular. Evaluating at $gx$ for a suitable monomial matrix $x\in G(K)$ gives any $j\times j$ minor of $g$ up to a nonzero scalar, and $\pr{\lambda}{w_0\omega_j}=\lambda_{d-j+1}+\dots+\lambda_d$. For $j=d$ the second condition gives $\det g^{-1}\in t^{-\abs\lambda}R[[t]]$.
\end{proof}

\subsection{Frames and closedness}

\begin{lemma}\label{lem:closed}
\begin{enumerate}
\item Every $L\in\Gr_G(R)$ has a frame Zariski locally on $\operatorname{Spec}R$.
\item For $g\in G(R((t)))$, the lattice $g\Lambda_0$ lies in $\FM_\lambda(R)$ if and only if $g$ satisfies~\eqref{eq:coeff}.
\item $\FM_\lambda$ is a closed subfunctor of $\Gr_G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As $L$ is a direct summand of some $R[[t]]^k$, there are matrices $V$ and $W$ over $R((t))$ such that the columns of $V$ span $L$, $VW=1$ and $E=WV$ is an idempotent over $R[[t]]$. At a residue field, $E$ modulo $t$ has rank $d$. Lift a factorization of this reduction through $R^d$ and invert the corresponding determinant. This splits off a free summand of rank $d$ of $L$, which equals $L$ because both span $R((t))^d$. For $\SL_d$ rescale the first column to make the determinant one (\lean{LatLib/\allowbreak{}Lattice}).

(2) Two frames of one lattice differ by right multiplication with an element of $G(R[[t]])$, and~\eqref{eq:coeff} is stable under base change. Apply Proposition~\ref{prop:coeff}.

(3) On a framed lattice the condition is cut out by the coefficients that~\eqref{eq:coeff} requires to vanish. Membership in $\FM_\lambda$ is local on $\operatorname{Spec}R$, so these ideals glue over a finite cover (\lean{LatLib/\allowbreak{}Cover}, \lean{LatLib/\allowbreak{}Closed}).
\end{proof}

\subsection{From minors to matrices}
Write $\lambda=(m,\dots,m)+\nu$ with $m=\lambda_d$ and $\nu=(\nu_1\ge\dots\ge\nu_d=0)$, and put $N=\nu_1+\dots+\nu_d$. We regard $\nu$ as a partition of $N$. If $g$ satisfies the minor bounds, then $g=t^mg_0$ with $g_0$ over $R[[t]]$, $\det g_0=t^Nu$ for a unit $u$, and $t^{D_\nu(r)}$ divides every $(d-r)\times(d-r)$ minor of $g_0$ for $0\le r<d$. In particular $h_0=u^{-1}\adj(g_0)$ satisfies $g_0h_0=h_0g_0=t^N$.

For an $N\times N$ matrix $A$ over $R$ with $A^N=0$ and vectors $\psi_1,\dots,\psi_d\in R^N$, let $\pi_{A,\psi}\colon R[[t]]^d\to R^N$ be the $R$-linear map sending $t^ae_i$ to $A^a\psi_i$. We say that $(A,\psi)$ \emph{presents} a matrix $g_0$ over $R[[t]]$ if $\pi_{A,\psi}$ is surjective with kernel $g_0R[[t]]^d$.

\begin{lemma}\label{lem:fit}
Let $g$ satisfy the minor bounds, with $g_0$ as above, and let $N\ge 1$. Zariski locally on $\operatorname{Spec}R$, the matrix $g_0$ is presented by some $(A,\psi)$ such that $A$ satisfies the conditions of $J_\nu$.
\end{lemma}

\begin{proof}
\emph{Local freeness.} Let $\alpha$ and $\beta$ be the endomorphisms of the free $R$-module $F=(R[[t]]/t^N)^d$ induced by $g_0$ and $h_0$. The cokernel of $g_0$ is that of $\alpha$. Over a field the complex $\cdots\to F\xrightarrow{\alpha}F\xrightarrow{\beta}F\to\cdots$ is exact. At a residue field choose tuples $c$ and $b$ in $F$ such that $\alpha c$ is a basis of the image of $\alpha$ and $\beta b$ a basis of the image of $\beta$. Then $(\alpha c,b)$ and $(c,\beta b)$ are bases of $F$. Lift $c$ and $b$ to $R$ and invert the determinants of these two square matrices. Then $F=\operatorname{im}(\alpha c)\oplus\operatorname{im}b$, and $\operatorname{im}\alpha=\operatorname{im}(\alpha c)$ because $F=\operatorname{im}c+\operatorname{im}(\beta b)$. So the cokernel is free, say of rank $k$ (\lean{LatLib/\allowbreak{}Free}, \lean{LatLib/\allowbreak{}Trunc}). Let $A$ be the action of $t$ and $\psi_i$ the image of $e_i$.

\emph{Fitting ideals.} The same $R[[t]]$-module is the cokernel of $t-A$. Comparing the $r$-th Fitting ideals of the two presentations, the ideal generated by the $(k-r)\times(k-r)$ minors of $t-A$ equals the one generated by the $(d-r)\times(d-r)$ minors of $g_0$. For $r=0$, $\det(t-A)$ and $t^N$ generate the same ideal of $R[[t]]$. Since $A^N=0$, the monic polynomial $\det(z-A)$ divides a power of $z$, so over a nonzero ring it equals $z^N$ and $k=N$. For $r<d$ the $(N-r)\times(N-r)$ minors of $z-A$ are divisible by $z^{D_\nu(r)}$, and for $r\ge d$ we have $D_\nu(r)=0$ (\lean{LatLib/\allowbreak{}Eval}).
\end{proof}

The correspondence between lattices and matrices acting on their cokernels is that of Pappas and Rapoport~\cite[\S4, Theorem~4.1]{PR}; see also~\cite[\S2.3]{MWY2}.

\subsection{Staircase charts}
A \emph{staircase} is a tuple $\gamma=(\gamma_1,\dots,\gamma_d)$ of nonnegative integers with sum $N$. For $(A,\psi)$ let $T_\gamma$ be the $N\times N$ matrix with columns $A^a\psi_i$ for $a<\gamma_i$.

\begin{lemma}\label{lem:chart}
Let $A^N=0$.
\begin{enumerate}
\item If $\det T_\gamma$ is a unit, let $s\colon R^N\to R[[t]]^d$ be the section of $\pi_{A,\psi}$ with values in the span of the $t^ae_i$ with $a<\gamma_i$. Then $(A,\psi)$ presents the matrix $g_\gamma$ with columns $t^{\gamma_i}e_i-s(A^{\gamma_i}\psi_i)$.
\item If $R$ is a field and $\pi_{A,\psi}$ is surjective, then $T_\gamma$ is invertible for some staircase $\gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The columns of $g_\gamma$ lie in the kernel. It suffices to show that $x-s(\pi_{A,\psi}x)$ lies in the image of $g_\gamma$ for all $x$, and we may take $x=t^ae_i$. For $a\le\gamma_i$ this is clear. For larger $a$, write $t^{a-1}e_i$ as an element of the image plus a combination of the $t^{a'}e_{i'}$ with $a'<\gamma_{i'}$, and multiply by $t$.

(2) Choose $\gamma$ with $\sum_i\gamma_i$ maximal such that the vectors $A^a\psi_i$, $a<\gamma_i$, are independent. Their span contains every $A^{\gamma_i}\psi_i$, hence is stable under $A$ and contains every $\psi_i$.
\end{proof}

\begin{lemma}\label{lem:cell}
If $(A,\psi)$ presents $g_0$ over $K$ and $A\in\orb_\nu$, then $t^mg_0\Lambda_0$ lies in the orbit $G(K[[t]])\,t^\lambda\Lambda_0$.
\end{lemma}

\begin{proof}
Let $\tau_i$ generate the $i$-th Jordan chain of $A$, or be zero if $\nu_i=0$. Then $(A,\tau)$ presents $\operatorname{diag}(t^{\nu_1},\dots,t^{\nu_d})$. Both tuples span $K^N/AK^N$, so there is an automorphism of $K^d$ carrying one induced surjection onto $K^N/AK^N$ to the other. Lifting it gives $h\in\GL_d(K[[t]])$ with $\pi_{A,\psi}\circ h=\pi_{A,\tau}$. Hence $g_0\Lambda_0=h\operatorname{diag}(t^{\nu_i})\Lambda_0$. For $\SL_d$ rescale the first column of $h$ by a unit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fm}]
By Proposition~\ref{prop:coeff}(2) and Lemma~\ref{lem:closed}, $\FM_\lambda$ is a closed subfunctor containing the orbit, so $\Gr_{\le\lambda}\subset\FM_\lambda$.

Conversely, let $L\in\FM_\lambda(R)$ and let $Z$ be a closed subfunctor containing the orbit. Membership in $Z$ may be checked Zariski locally, so we may assume $L=g\Lambda_0$ with $g$ satisfying the minor bounds. If $N=0$, then $g_0$ is invertible and $L=t^m\Lambda_0$ is the base change of a point of the orbit. Let $N\ge 1$. By Lemma~\ref{lem:fit} we may assume that $g_0$ is presented by $(A,\psi)$ with $A$ satisfying the conditions of $J_\nu$, and by Lemma~\ref{lem:chart}(2) that $\det T_\gamma$ is a unit for some staircase $\gamma$.

Consider the frame space of Section~\ref{sec:lin} with $d$ vectors and the ring
\[
\mathcal U_\gamma=(K[X,\psi]/J_\nu K[X,\psi])[1/\det T_\gamma].
\]
Over $\mathcal U_\gamma$ the universal pair presents the matrix $g_\gamma$ of Lemma~\ref{lem:chart}(1). Since $\det(z-X)=z^N$ there, $\det g_\gamma$ generates $t^N\mathcal U_\gamma[[t]]$, and $L_\gamma=t^mg_\gamma\Lambda_0$ lies in $\Gr_G(\mathcal U_\gamma)$. Let $I\subset\mathcal U_\gamma$ cut out membership of $L_\gamma$ in $Z$. By Lemma~\ref{lem:cell}, every element of $I$ vanishes at the $K$-points of $\mathcal U_\gamma$ over $\orb_\nu$. By Lemma~\ref{lem:points} and Theorem~\ref{thm:rad}, $J_\nu=I(\orb_\nu)$. Reading off coefficients in the variables $\psi$, every element of $K[X,\psi]$ vanishing over $\orb_\nu$ lies in $J_\nu K[X,\psi]$, and it follows that an element of $\mathcal U_\gamma$ vanishing at these points is zero. Thus $I=0$ and $L_\gamma\in Z(\mathcal U_\gamma)$. Base change along the map $\mathcal U_\gamma\to R$ defined by $(A,\psi)$ gives $L\in Z(R)$.
\end{proof}

\begin{corollary}\label{cor:minor}
An element $g\in G(R((t)))$ satisfies the \FMK{} bounds if and only if it satisfies the minor bounds.
\end{corollary}

\begin{proof}
One direction is Proposition~\ref{prop:coeff}. For the other, the preceding proof used only the minor bounds, so $g\Lambda_0$ lies in $\FM_\lambda(R)$.
\end{proof}

\appendix
\section{Correspondence with the Lean formalization}\label{app:lean}

\subsection{Code and verification}
The Lean formalization is available at the commit cited in~\cite{Repo}. It uses Lean v4.36.0, Mathlib~\cite{Mathlib} at commit \texttt{fc4f59e5\allowbreak{}77feb1a4\allowbreak{}956671bc\allowbreak{}04ac18aa\allowbreak{}af8cd842} and the Tau Ceti library~\cite{TauCeti} at commit \texttt{d91980bd\allowbreak{}c255e6e5\allowbreak{}0506be14\allowbreak{}7ad9bcb8\allowbreak{}8eb9fcc0}, both fetched as dependencies. The file \lean{Challenge\allowbreak{}.lean} contains the definitions behind Theorems~\ref{thm:weyman} and~\ref{thm:fm} and states both as the two clauses of a single theorem. It imports only Mathlib. The proof is in \lean{Solution\allowbreak{}.lean} and in the 104 modules under the directory \lean{WeymanEquations}. Together with \lean{Challenge\allowbreak{}.lean} these files have 28{,}374 lines, headers included. The development is too large to accompany this paper. The ancillary file \lean{anc/\allowbreak{}lean/\allowbreak{}Challenge\allowbreak{}.lean} is a copy of the definitions and the statement, and the full proof is at the cited commit.

The script \lean{scripts/\allowbreak{}verify\allowbreak{}.sh} of the repository confirms that all dependencies are at their pinned commits and runs \texttt{lake comparator}. This tool checks that the proof establishes the stated theorem and depends on no axioms other than \lean{propext}, \lean{Quot\allowbreak{}.sound} and \lean{Classical\allowbreak{}.choice}. In the default mode of the script, which was run on 2 January 2027, the proof is replayed through Lean's kernel and through the independent kernel \lean{con-ron}.

The module \lean{Sanity} contains checks on the meaning of the definitions. It shows that the range of the index $i$ in Weyman's list, which Lean writes without subtraction, is the range $i\le\min(p_i,N-p_i)$ and that every generator used has $i\le p$. It lists the indices $(i,p_i)$ for several partitions. It shows that for $\SL_d$ the exponents in~\eqref{eq:fm} do not change when $\eta$ is shifted by a multiple of $(1,\dots,1)$, and that $t^\lambda\Lambda_0$ lies in its orbit and a point of the orbit in $\Gr_G(K)$ lies in $\Gr_{\le\lambda}$. This module is built with the project and lies outside the comparison.

\subsection{Table of correspondences}
Table~\ref{tab:lean} lists, for each numbered statement, the Lean declarations that express or prove it. Files are given relative to \lean{WeymanEquations}, here and in the text, except \lean{Challenge} and \lean{Solution}. Declarations in \lean{Challenge} and \lean{Solution} lie in the namespace \lean{WeymanEquations}. All others lie in \lean{WeymanProof}, in a subnamespace named after the folder of their file, or in \lean{WeymanProof\allowbreak{}.Shared} for \lean{Main}. These prefixes are omitted. The ancillary file \lean{anc/\allowbreak{}correspondence\allowbreak{}.csv} gives full names and line numbers, also for unnumbered definitions. In that file, \emph{direct} means that the declaration states the same fact, \emph{weakening} that the paper states less than the declaration, \emph{composition} that the fact follows from the listed declarations by elementary steps, and \emph{cited} that a remark reports known results from the literature.

{\footnotesize
\begin{longtable}{@{}l>{\raggedright\arraybackslash}p{0.45\textwidth}>{\raggedright\arraybackslash}p{0.29\textwidth}@{}}
\caption{Numbered statements and the corresponding Lean declarations.}\label{tab:lean}\\
\toprule
Paper & Lean declarations & Files \\
\midrule
\endfirsthead
\toprule
Paper & Lean declarations & Files \\
\midrule
\endhead
\bottomrule
\endfoot
Theorem~\ref{thm:weyman} & \lean{weyman\_\allowbreak{}and\_\allowbreak{}finkelbergMirkovic} & \lean{Solution} \\
Theorem~\ref{thm:fm} & \lean{weyman\_\allowbreak{}and\_\allowbreak{}finkelbergMirkovic} & \lean{Solution} \\
Definition~\ref{def:J} & \lean{tailSum}, \lean{TanCond}, \lean{tanGens}, \lean{tanIdeal} & \lean{Shared/\allowbreak{}Interface} \\
Lemma~\ref{lem:succ} & \lean{wMem\_\allowbreak{}succ} & \lean{AlgLib/\allowbreak{}Generators} \\
Lemma~\ref{lem:incl} & \lean{vMem\_\allowbreak{}of\_\allowbreak{}wMem}, \lean{wMem\_\allowbreak{}of\_\allowbreak{}vMem} & \lean{AlgLib/\allowbreak{}Generators} \\
Proposition~\ref{prop:gen} & \lean{weymanC}, \lean{jMem\_\allowbreak{}iff\_\allowbreak{}weymanMem} & \lean{AlgLib/\allowbreak{}Weyman}, \lean{AlgLib/\allowbreak{}Generators} \\
Lemma~\ref{lem:points} & \lean{pointsC}, \lean{tanCond\_\allowbreak{}iff\_\allowbreak{}sum\_\allowbreak{}sub\_\allowbreak{}le}, \lean{zeroLocus\_\allowbreak{}tanIdeal} & \lean{AlgLib/\allowbreak{}Points} \\
Proposition~\ref{prop:lin} & \lean{linC} & \lean{AlgLib/\allowbreak{}Linear} \\
Definition~\ref{def:E} & \lean{tanRels}, \lean{EMod}, \lean{EMod\allowbreak{}.weightSpace}, \lean{KillsTan} & \lean{AlgLib/\allowbreak{}Module} \\
Lemma~\ref{lem:rels} & \lean{killsTan\_\allowbreak{}plk}, \lean{dvd\_\allowbreak{}det\_\allowbreak{}of\_\allowbreak{}minorDvd} & \lean{AlgLib/\allowbreak{}Rels} \\
Definition~\ref{def:dim} & \lean{peel}, \lean{choices}, \lean{weightDim} & \lean{AlgLib/\allowbreak{}Shape} \\
Theorem~\ref{thm:dim} & \lean{EMod\allowbreak{}.finrank\_\allowbreak{}weightSpace}, \lean{EMod\allowbreak{}.finrank\_\allowbreak{}weightSpace\_\allowbreak{}le} & \lean{AlgLib/\allowbreak{}Dimension}, \lean{AlgLib/\allowbreak{}Module} \\
\eqref{eq:trade} & \lean{esym\_\allowbreak{}update\_\allowbreak{}mem} & \lean{AlgLib/\allowbreak{}Upper} \\
Lemma~\ref{lem:peel} & \lean{IsTanMap\allowbreak{}.rel\_\allowbreak{}peel}, \lean{IsTanMap\allowbreak{}.rel\_\allowbreak{}pending} & \lean{AlgLib/\allowbreak{}Upper} \\
Lemma~\ref{lem:upper} & \lean{IsTanMap\allowbreak{}.spannedBy}, \lean{spannedBy\_\allowbreak{}glue} & \lean{AlgLib/\allowbreak{}Upper}, \lean{AlgLib/\allowbreak{}Module} \\
Lemma~\ref{lem:match} & \lean{canonical\_\allowbreak{}of\_\allowbreak{}okey\_\allowbreak{}le}, \lean{moves}, \lean{okey} & \lean{AlgLib/\allowbreak{}Matching} \\
Lemma~\ref{lem:lower} & \lean{IsCyclic\allowbreak{}.hasIndep\_\allowbreak{}glue}, \lean{IsCyclic\allowbreak{}.hasIndep}, \lean{isCyclic\_\allowbreak{}genPlk} & \lean{AlgLib/\allowbreak{}Lower}, \lean{AlgLib/\allowbreak{}Eval} \\
Definition~\ref{def:sec} & \lean{TWord}, \lean{Datum\allowbreak{}.Equiv}, \lean{Datum\allowbreak{}.IsSec}, \lean{Datum\allowbreak{}.Sec} & \lean{Shared/\allowbreak{}Engine}, \lean{Shared/\allowbreak{}Datum} \\
Lemma~\ref{lem:good} & \lean{BS\allowbreak{}.good}, \lean{Datum\allowbreak{}.Good}, \lean{Engine} & \lean{BundleLib/\allowbreak{}Good}, \lean{Shared/\allowbreak{}Datum}, \lean{Shared/\allowbreak{}Engine} \\
Lemma~\ref{lem:bound} & \lean{BS\allowbreak{}.bound\_\allowbreak{}lw}, \lean{BS\allowbreak{}.bound\_\allowbreak{}nil\_\allowbreak{}lw}, \lean{BS\allowbreak{}.acyclic\_\allowbreak{}of\_\allowbreak{}evInf}, \lean{BS\allowbreak{}.RAct\allowbreak{}.tri}, \lean{BS\allowbreak{}.tri\_\allowbreak{}bound} & \lean{BundleLib/\allowbreak{}Bound}, \lean{BundleLib/\allowbreak{}P1}, \lean{BundleLib/\allowbreak{}Borel}, \lean{BundleLib/\allowbreak{}Euler} \\
Lemma~\ref{lem:cartier} & \lean{spec}, \lean{Spec}, \lean{Fr\allowbreak{}.kapOn\_\allowbreak{}mob\_\allowbreak{}poly}, \lean{Fr\allowbreak{}.kapOn\_\allowbreak{}inv\_\allowbreak{}poly}, \lean{St\allowbreak{}.trans}, \lean{St\allowbreak{}.eqv\_\allowbreak{}all} & \lean{SplitLib/\allowbreak{}CartierSections}, \lean{SplitLib/\allowbreak{}CartierMobius}, \lean{SplitLib/\allowbreak{}Step}, \lean{SplitLib/\allowbreak{}StepOut} \\
Proposition~\ref{prop:split} & \lean{splitC}, \lean{spl\_\allowbreak{}spec}, \lean{theta}, \lean{rel\_\allowbreak{}theta}, \lean{InMask} & \lean{SplitLib/\allowbreak{}Split}, \lean{SplitLib/\allowbreak{}Theta}, \lean{Shared/\allowbreak{}Engine} \\
Theorem~\ref{thm:gen} & \lean{GenC}, \lean{liftC}, \lean{engineC} & \lean{Shared/\allowbreak{}Wedge}, \lean{AlgLib/\allowbreak{}Peel}, \lean{Main} \\
Lemma~\ref{lem:dict} & \lean{Wd\allowbreak{}.IsQuot}, \lean{Wd\allowbreak{}.dminor}, \lean{Wd\allowbreak{}.wedgeCoord\_\allowbreak{}eq}, \lean{Wd\allowbreak{}.exists\_\allowbreak{}dminor\_\allowbreak{}eq} & \lean{LatLib/\allowbreak{}Dict} \\
Lemma~\ref{lem:cyc} & \lean{Wd\allowbreak{}.cycLat}, \lean{Wd\allowbreak{}.reach\_\allowbreak{}cycLat}, \lean{reach\_\allowbreak{}fam} & \lean{LatLib/\allowbreak{}Cyc}, \lean{SplitLib/\allowbreak{}CycReach} \\
Proposition~\ref{prop:span} & \lean{linearIndependent\_\allowbreak{}cf}, \lean{linearIndependent\_\allowbreak{}minor}, \lean{sec\_\allowbreak{}le\_\allowbreak{}span}, \lean{sum\_\allowbreak{}deg}, \lean{spanC} & \lean{SplitLib/\allowbreak{}Span}, \lean{SplitLib/\allowbreak{}CycMinor}, \lean{SplitLib/\allowbreak{}CycCount} \\
Lemma~\ref{lem:lift} & \lean{tower}, \lean{twr}, \lean{Valid}, \lean{exists\_\allowbreak{}lift} & \lean{AlgLib/\allowbreak{}Lift} \\
Lemma~\ref{lem:peelbs} & \lean{peelPt}, \lean{Secs\allowbreak{}.peel\_\allowbreak{}left\_\allowbreak{}mem}, \lean{Secs\allowbreak{}.peel\_\allowbreak{}right\_\allowbreak{}mem}, \lean{Secs\allowbreak{}.equiv\_\allowbreak{}peel} & \lean{Shared/\allowbreak{}Engine}, \lean{AlgLib/\allowbreak{}Peeling} \\
Lemma~\ref{lem:block} & \lean{Wd\allowbreak{}.blk}, \lean{Wd\allowbreak{}.reach\_\allowbreak{}blk} & \lean{LatLib/\allowbreak{}Block} \\
Lemma~\ref{lem:word} & \lean{Wd\allowbreak{}.wordY}, \lean{Wd\allowbreak{}.chainW\_\allowbreak{}forward}, \lean{Wd\allowbreak{}.reach\_\allowbreak{}chainW}, \lean{Wd\allowbreak{}.exists\_\allowbreak{}frame\_\allowbreak{}wordY}, \lean{Wd\allowbreak{}.reach\_\allowbreak{}wordY}, \lean{Wd\allowbreak{}.reach\_\allowbreak{}top} & \lean{LatLib/\allowbreak{}Word}, \lean{LatLib/\allowbreak{}Chain} \\
Proposition~\ref{prop:core} & \lean{CoreC}, \lean{linRels}, \lean{Wd\allowbreak{}.exists\_\allowbreak{}homog}, \lean{bridgeC} & \lean{Shared/\allowbreak{}CoreSteps}, \lean{LatLib/\allowbreak{}Bridge} \\
Lemma~\ref{lem:cone} & \lean{cost\_\allowbreak{}lt}, \lean{isBasis\_\allowbreak{}image}, \lean{IsBasis\allowbreak{}.isRadical}, \lean{isRadical\_\allowbreak{}gen}, \lean{isRadical\_\allowbreak{}topPart}, \lean{coneC} & \lean{LatLib/\allowbreak{}Anti}, \lean{LatLib/\allowbreak{}Groebner}, \lean{LatLib/\allowbreak{}Cone} \\
Theorem~\ref{thm:rad} & \lean{tanIdeal\_\allowbreak{}isRadical}, \lean{reducedC\_\allowbreak{}of}, \lean{reducedPosC\_\allowbreak{}of}, \lean{isRadical\_\allowbreak{}tanIdeal\_\allowbreak{}rat}, \lean{isRadical\_\allowbreak{}zIdeal\_\allowbreak{}of\_\allowbreak{}rat} & \lean{Main}, \lean{AlgLib/\allowbreak{}Assemble}, \lean{AlgLib/\allowbreak{}Transfer}, \lean{AlgLib/\allowbreak{}Spread} \\
Definition~\ref{def:gr} & \lean{IsLattice}, \lean{detLat}, \lean{InGr}, \lean{latOf}, \lean{baseChange} & \lean{Challenge} \\
Definition~\ref{def:fm} & \lean{stdWeylLat}, \lean{IsAct}, \lean{weylLat}, \lean{FMBound}, \lean{InFM} & \lean{Challenge} \\
Definition~\ref{def:sch} & \lean{torusLoop}, \lean{schubertCell}, \lean{IsClosedSub}, \lean{InSchubert} & \lean{Challenge} \\
Lemma~\ref{lem:weyl} & \lean{lowB\_\allowbreak{}of\_\allowbreak{}dom}, \lean{lowB\_\allowbreak{}neg}, \lean{finite\_\allowbreak{}induced} & \lean{BundleLib/\allowbreak{}Weights} \\
Proposition~\ref{prop:coeff} & \lean{CoeffBound}, \lean{MinorBound}, \lean{fmBound\_\allowbreak{}iff}, \lean{coeffBound\_\allowbreak{}mul}, \lean{coeffBound\_\allowbreak{}of\_\allowbreak{}inCell}, \lean{minorBound\_\allowbreak{}of\_\allowbreak{}coeffBound}, \lean{weylC} & \lean{Shared/\allowbreak{}Interface}, \lean{BundleLib/\allowbreak{}Coeff}, \lean{BundleLib/\allowbreak{}Minor}, \lean{BundleLib/\allowbreak{}Weyl} \\
Lemma~\ref{lem:closed} & \lean{exists\_\allowbreak{}frame\_\allowbreak{}near}, \lean{Hyp\allowbreak{}.inFM\_\allowbreak{}iff}, \lean{Hyp\allowbreak{}.closed} & \lean{LatLib/\allowbreak{}Lattice}, \lean{LatLib/\allowbreak{}Closed} \\
Lemma~\ref{lem:fit} & \lean{Presents}, \lean{exists\_\allowbreak{}presents}, \lean{Cert\allowbreak{}.spec}, \lean{Presents\allowbreak{}.fitting}, \lean{Presents\allowbreak{}.charpoly\_\allowbreak{}eq}, \lean{Bd\allowbreak{}.tanCond} & \lean{LatLib/\allowbreak{}Eval}, \lean{LatLib/\allowbreak{}Trunc}, \lean{LatLib/\allowbreak{}Free}, \lean{LatLib/\allowbreak{}Shape} \\
Lemma~\ref{lem:chart} & \lean{Chart}, \lean{Chart\allowbreak{}.presents}, \lean{exists\_\allowbreak{}chart} & \lean{LatLib/\allowbreak{}Chart}, \lean{LatLib/\allowbreak{}Frame} \\
Lemma~\ref{lem:cell} & \lean{exists\_\allowbreak{}change}, \lean{mem\_\allowbreak{}cell} & \lean{LatLib/\allowbreak{}Cell} \\
Corollary~\ref{cor:minor} & \lean{fmBound\_\allowbreak{}iff\_\allowbreak{}minors} & \lean{Main} \\
\end{longtable}
}

\subsection{Numbering in the sources}
Where the bibliography gives an arXiv version, numbering and pages refer to that version. For~\cite{SW} the numbering is that of the preprint of 10 September 1997.

\subsection{Differences between the text and the formal statements}

\emph{Organization.} The main steps are propositions whose names end in \lean{C}, collected in the folder \lean{Shared}. A declaration proving one of them may take others as hypotheses, and all of these are discharged in \lean{Main}. In Lean all indices start at $0$.

\emph{The formal statement.} Theorems~\ref{thm:weyman} and~\ref{thm:fm} are the two clauses of \lean{weyman\_\allowbreak{}and\_\allowbreak{}finkelbergMirkovic}. Weyman's list is the set of generators spanning the listed spaces $V_{i,p}$. A matrix has Jordan type $\mu$ when there is a basis $(e_{i,j})$ indexed by the boxes of $\mu$ with $Ae_{i,0}=0$ and $Ae_{i,j+1}=e_{i,j}$ (\lean{HasJordanType}). This direction is opposite to the one chosen for $A_\mu$ in Section~\ref{sec:lin}, which does not affect the Jordan type.

\emph{Comparison of generators.} In Definition~\ref{def:J}, $D(r)$ is \lean{tailSum}, and Lean allows arbitrary tuples of row and column indices, repeated indices giving zero. The spaces $W_{k,s}$ and $V_{i,p}$ enter Lemmas~\ref{lem:succ} and~\ref{lem:incl} through the predicates \lean{WMem} and \lean{VMem}, which say that all their generators lie in a fixed ideal of an arbitrary commutative ring. The pair $(F,\gamma)$ is the structure \lean{Frame} with fields \lean{P} and \lean{c}, and \lean{VMem} uses the elements $g_p(O,\emptyset)$ directly. The counterpart of Lemma~\ref{lem:succ} does not assume $s<k$, the conclusion being vacuous otherwise.

\emph{The module $E_\mu$.} Lean presents $E_\mu(W)$ as the quotient of the space \lean{Tens} of formal combinations of tuples of basis vectors of $W[t]$ by the relations of the exterior power and the Tanisaki relations together. The inequality $s>\abs S-D_\nu(n-\abs S)$ is written $\abs S<s+D_\nu(n-\abs S)$. Lemma~\ref{lem:rels} is proved over any commutative ring. In Theorem~\ref{thm:dim} the weight is given by a tuple of letters and the multiplicities are read along any list of distinct letters containing them. The counterpart of~\eqref{eq:trade} asserts that the left side lies in every subspace containing the terms on the right.

\emph{The two bounds.} An admissible map is a function on exponent vectors satisfying \lean{IsTanMap} modulo a subspace and on a subset of the positions, which serves for the quotients by $F_{>m}$. The bounds are expressed by \lean{SpannedBy} and \lean{HasIndep}. The induction for the lower bound is carried out for any function $\Psi$ satisfying the axioms \lean{IsCyclic}, which record the vanishing outside $\mu$ and on repeated entries, nonvanishing on complete configurations and the existence of the operators $T_{w,M}$. The colexicographic order is encoded by the integer $\sum_{i\in I}2^i$.

\emph{Words and coordinates.} In \lean{LatLib} the ambient space is the space \lean{Vec} of all functions $\Z\to K$, and $E_i$ consists of those vanishing below $i$. The set $\Delta$ is called \lean{D}, and coordinates are computed in the window $[-R,R)$. The properties of the groups and of $\mathcal F$ needed later are collected in the interfaces \lean{Datum} and \lean{Fock}.

\emph{Sections.} Sections are functions on lists of group elements. Lean allows an exponent of $\rho$ in every position (\lean{SWord}), and $H^0(w,\mathbf t)$ is the span of the restrictions of sections to $\SL_2(K)^n$. The properties used in Section~\ref{sec:deg}, including Lemmas~\ref{lem:good}(2), \ref{lem:bound} and~\ref{lem:peelbs} and Proposition~\ref{prop:split}, are the fields of an interface \lean{Engine}. Lemma~\ref{lem:lift} and Proposition~\ref{prop:span} are proved for every such interface. The set $\Sigma$ is a list of Boolean values.

\emph{Frobenius splitting.} The counterpart \lean{Spec} of Lemma~\ref{lem:cartier} also covers the empty word and states equivariance for the twisted action on slices, with the factor $\rho^{q-1}$ attached to the preceding position. The counterpart of Proposition~\ref{prop:split} covers the empty word as well.

\emph{Cyclic words and towers.} The signed minors of Lemma~\ref{lem:dict} are given by \lean{dminor}, indexed by $\Delta$. For Proposition~\ref{prop:span} the folder \lean{SplitLib} has its own proof of Lemma~\ref{lem:cyc} (\lean{reach\_\allowbreak{}fam}), in which $\psi$ is given by its values on the $e_y$ inside a window and is assumed nonzero at $e_{n-1}$. A tail of a tower is a pair consisting of its length and the list selecting the return path, and the tails are listed with the outermost first.

\emph{Weyl modules and lattices.} Regular functions on $G$ are represented by polynomials in the matrix entries and in the inverse of the determinant, and $\Ind_B^G(\eta)$ consists of their restrictions to $G(K)$. The lattice $\bigwedge^dL$ is the span of the determinants of $d$-tuples of elements of $L$. Elements of $V(\eta)\otimes R((t))$ are recorded as functions from the induced module to $R((t))$. The relation $w=gv$ is \lean{IsAct}: for every $f$ the translate $x\mapsto f(gx)$ is some finite sum $\sum_ka_kf_k$, and $w(f)=\sum_ka_kv(f_k)$ for every such expression. The lattices $L^0_\eta$ and $L_\eta$ are the $R[[t]]$-spans of the elements $v$ and $gv$. All $K$-algebras lie in the universe of $K$.

\emph{Bounds.} The counterparts of Lemma~\ref{lem:weyl} hold for every weight $\nu$. Membership in $t^nR[[t]]$ means that all coefficients below $n$ vanish (\lean{ValGE}), and~\eqref{eq:coeff} is imposed on representatives. In the minor bounds, the condition on $\det g$ is expressed by adding $\det g^{-1}\in t^{-\abs\lambda}R[[t]]$. Proposition~\ref{prop:coeff}(1),~(2) and the implication in~(3) are passed on as the hypotheses \lean{Hyp}.

\emph{Presentations and charts.} The decomposition $\lambda=(m,\dots,m)+\nu$ is the structure \lean{Shape}, which allows any decomposition with nonnegative $\nu$. Local freeness in Lemma~\ref{lem:fit} is witnessed by a certificate \lean{Cert} of matrices, and the identification $k=N$ assumes that $R$ is nonzero. A staircase is a \lean{Chart}, which includes an enumeration of its boxes, and $\mathcal U_\gamma$ is \lean{UC}. Zariski local statements are phrased as the existence, near each residue field, of an element $f$ such that the statement holds over $R_f$.

\subsection{Code from other sources}
The proof builds on Mathlib~\cite{Mathlib}, the repository \lean{leanprover-community/\allowbreak{}mathlib4} at commit \texttt{fc4f59e5\allowbreak{}77feb1a4\allowbreak{}956671bc\allowbreak{}04ac18aa\allowbreak{}af8cd842}, the work of the Mathlib community distributed under the Apache License~2.0. It also builds on the Tau Ceti library~\cite{TauCeti}, the repository \lean{TauCetiProject/\allowbreak{}TauCeti} at commit \texttt{d91980bd\allowbreak{}c255e6e5\allowbreak{}0506be14\allowbreak{}7ad9bcb8\allowbreak{}8eb9fcc0}, the work of the Tau Ceti contributors distributed under the Apache License~2.0. From the Tau Ceti library the proof uses identities for determinants, the Cauchy--Binet formula through \Pl{} coordinates, the divisibility of minors and the LDU decomposition of matrices; results on Jordan chain bases, conjugation of matrices and closures of nilpotent orbits; minors and Fitting ideals; reduced tensor products; and homogeneous components, remainders modulo Gr\"obner bases and weighted monomial orders in polynomial rings.

\section*{Statement on the use of AI}

The results, proofs, formalization and text of this paper were produced autonomously by AI agents. The submitter set up the multi-agent proof search in which they ran and is responsible for the submission. No human mathematical contribution is claimed. Dates are in US Eastern time.

\emph{Discovery and proof.} An agent running on Grok was exploring an unrelated problem. From about 8:08 to 9:27~a.m.\ on 31 December 2026 it worked informally on the shuffle ideal of the affine Grassmannian. Its notebook for that work lists as sources \cite{MWY1,MWY2,KLMW} and the preprints arXiv:2207.00802 and arXiv:math/0411017, and records a filtration that bounds the dimension of a module presented by exchange relations. The draft of that work lists as read \cite{MWY1,MWY2,KLMW,CFL,FL,Zh,Mg} and arXiv:2207.00802, 1111.4640, 2011.08374, 2610.07461 and math/0312478. At about 9:28~a.m.\ the agent took up the question of this paper. Its notebook entry cites Section 1.3.2 of \cite{MWY1} and notes the known cases from \cite{KLMW,MWY2}. At about 10:03~a.m.\ it recorded that the proof was complete, naming the module presented by Tanisaki relations, the filtration of Garsia and Procesi and of Griffin, and Fitting ideals. The informal proof was finished at about 10:07~a.m. It lists nineteen sources as read: \cite{MWY1,MWY2,KMW,KMWY,KLMW,W02,PR,PRS,KPZ,Zh,CFL,FL,Gr,FrM,Mg,Hu} and the recent preprints \cite{BHY1,BHY2,LRVW}. It cites \cite{We89,FM,DCP,Ta,ES,GP,St,Ma,Li,Go} and the second part of the work of Pappas and Rapoport on local models only through these. The record does not show which of the sources first named in that draft were read before the idea of the proof. Neither the notebook nor either draft mentions \cite{LL}.

\emph{Formalization.} Early on 2 January 2027, a team of five agents running on Grok wrote the Lean proof. It follows the plan of the informal proof and replaces its cited or geometric inputs by direct arguments: evaluation at a Jordan matrix in place of the deformation of Tanisaki relations of \cite{FrM}, a Frobenius splitting and a dimension count on Bott--Samelson varieties in place of the cited dimension formula and standard monomial theory, and a homogenization and staircase charts in place of a smooth correspondence between lattices and matrices. The proof builds on Mathlib and the Tau Ceti library, credited in Appendix~\ref{app:lean}. On 2 January a further agent running on Grok packaged the repository: it split the proof into modules, renamed namespaces and two declarations, adapted the code to Lean's module system with a few small adjustments to proofs, removed references to the informal proof from comments, assembled the sanity checks and wrote the documentation and metadata.

\emph{Literature search.} An AI agent searched the literature on 31 December 2026 with 669 queries and lookups, followed the same day by five lookups in a GitHub code search. The search covered arXiv listings and full text; citing works in Semantic Scholar; zbMATH, Crossref, DataCite and HAL; Zenodo, Hexagon, aiXiv, alphaXiv, rStation, the Palomar registry, World Research State and other collections of AI-produced proofs; 253 repositories of AI-produced proofs; GitHub; MathOverflow and Left to Solve; the websites of authors working on the problem; and the web. A second search on 2 January 2027, with 274 queries and lookups, repeated most of this coverage and added Diderot and a further GitHub code search. Two shorter searches followed on 2 January. One, with 20 queries, checked arXiv, GitHub, recent preprints and those repositories. The latest, at about 7:15~a.m., checked arXiv, the versions of six source papers, GitHub, 264 repositories, rStation, recent preprints and the web. None found a proof or disproof of the statements or a new version of the source papers. The closest recent preprint is \cite{LL}, on a different object.

The search cannot exclude unpublished or private work. Most queries to OpenAlex were refused, and MathSciNet and Google Scholar were not searched. The book \cite{W03} is known only through its preface, a summary, a review and citing papers. Of \cite{St} only an excerpt of the first two pages and a review were read, and of the work of Kostant only the announcement \cite{KoA}. The works \cite{He,Lu,MR,Ja} are cited through other sources, as indicated in the text. The paper \cite{SW} was read in a preprint, and most papers with an arXiv link were read in that version. In the shorter searches only the top results of broad queries were read, and author sites and citation indexes were not checked again.

\emph{Review.} Separate AI reviewers examined the informal proof on 31 December 2026 and 1 January 2027. One sentence of that draft, on which bounds suffice for the general linear group, was corrected in a repair on 31 December. Other reviewers checked fidelity to the sources and novelty of the formal proof on 2 January 2027. Five further AI agents, independent of those that wrote the proof, each examined one of fidelity, vacuity, soundness, generality and style, and all accepted the proof on 2 January 2027 in its form before packaging. On the same day two more AI agents checked the citations, provenance and metadata of the repository. No human expert has reviewed this work.

\emph{Writing.} An agent running on Grok wrote this paper on 2 January 2027 from the Lean proof and its documentation, and checked its statements against the formalization.

\end{document}